\documentclass[10pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[letterpaper,margin=0.9in,headheight=15pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{hypertexnames=false,bookmarksdepth=2,pdftitle={Cyclotomic orthomorphisms and the spectrum of maximally nonassociative quasigroups},pdfauthor={Axiom Math}}
\newcommand{\repourl}{https://github.com/AxiomMath/progression-destroying-permutations}
\newcommand{\program}[1]{\href{\repourl/blob/main/#1}{\nolinkurl{#1}}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{plain}
\numberwithin{equation}{section}

\DeclareMathOperator{\spn}{span}
\newcommand{\id}{\mathrm{id}}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\title{Cyclotomic orthomorphisms and the spectrum of maximally nonassociative quasigroups}
\author{Axiom Math}
\subjclass[2020]{Primary 05B15, 20N05; Secondary 11T24, 05A05}
\keywords{orthomorphisms, cyclotomic orthomorphisms, Latin squares, quasigroups, maximally nonassociative quasigroups, character sums}
\begin{document}

\begin{abstract}
We prove that a maximally nonassociative quasigroup of order $n$ exists
for every $n\ge9$ except possibly the thirteen orders $10$, $11$, $12$,
$14$, $15$, $26$, $34$, $38$, $40$, $42$, $44$, $56$ and $77$, and in
particular at every order greater than $77$. A quasigroup is maximally
nonassociative if it is idempotent and $(x*y)*z=x*(y*z)$ holds only when
$x=y=z$. Dr\'apal and Wanless proved existence at every order $n\ge9$
outside a finite list and two infinite families, the orders $2p$ and $2pr$
with $p\le r<2p$ odd primes. We settle both families except at five orders
$2p$. We also prove a conjecture of Fear and Wanless, which completes the
classification of the finite fields and indices $d$ for which a cyclotomic
orthomorphism of least index $d$ orthogonal to a linear orthomorphism
exists.
This paper was generated by AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

An \emph{orthomorphism} of a finite field $F=\F_q$ is a permutation $f$ of
$F$ for which $f-\id$ is also a permutation; it is \emph{normalized} if
$f(0)=0$. Two orthomorphisms are \emph{orthogonal}, or \emph{mates}, if
their difference is a permutation. Orthomorphisms are the rows of Latin
squares with transversals, and families of pairwise orthogonal
orthomorphisms give mutually orthogonal Latin squares~\cite{Evans}. The
best understood orthomorphisms are the cyclotomic ones. A normalized
orthomorphism $f$ is \emph{cyclotomic of index $k$} if its slope
$f(x)/x$ is constant on the cosets of the subgroup of index $k$ in $F^*$,
and its \emph{least index} is the smallest such $k$. The linear maps
$x\mapsto ax$ with $a\ne0,1$ are the orthomorphisms of least index one.
This paper concerns two existence problems in which such maps are the
building blocks: mates of prescribed least index, and Latin squares
whose multiplication is as far from associative as possible.

\subsection{Mates of prescribed least index}

Fear and Wanless~\cite[Theorem~11]{FW} determined, for every prime power
$q$ and every divisor $d$ of $q-1$, whether $\F_q$ has an orthomorphism
of least index $d$ orthogonal to a linear orthomorphism, apart from the
pairs with $d>50$ and either $q=2d+1\equiv3\pmod4$ or $q=3d+1$. They found
ten exceptional pairs, exhaustive computation excluded further exceptions
with $d\le50$, and they conjectured that the ten pairs are the full list
of exceptions~\cite[\S4, after Theorem~11]{FW}. We prove this conjecture,
which completes the classification.

\begin{theorem}\label{h:FW}
Let $q$ be a prime power and $d$ a positive divisor of $q-1$. The field
$\F_q$ has a normalized orthomorphism of least index $d$ with a linear
mate if and only if
\[
 (q,d)\notin\{(2,1),(3,1),(3,2),(4,3),(5,2),(5,4),(7,2),(7,3),(7,6),(13,4)\}.
\]
\end{theorem}

By~\cite[Theorem~11]{FW}, Theorem~\ref{h:FW} is equivalent to the
following existence theorem for the two families.

\begin{theorem}\label{h:linear}\label{th:12}\label{res:D2:1}
Let $d>50$ be an integer and let $q$ be a prime power with either
$q=2d+1\equiv3\pmod4$ or $q=3d+1$. Then $\F_q$ has a normalized
orthomorphism of least index $d$ with a linear mate. If $q=2d+1$ is prime,
the mate can be taken to be $x\mapsto x/4$.
\end{theorem}

For prime $q=2d+1$ the mate $x\mapsto x/4$ exists for every odd $d\ge7$
(Lemma~\ref{res:D2:3}). In both families the subgroup of $F^*$ preserving the slope has order two
or three, and the difficulty is to keep the slope from having more
symmetry than prescribed. We construct the orthomorphism by changing a
linear map on a union of additive cosets, or on a translate of an orbit of
a small multiplicative subgroup, so that three differences remain
bijective at once. For prime $q=2d+1$ the construction reduces to an
explicit odd function on $\Z/q\Z$ with values in $\{0,\pm1,\pm2\}$.

Fear and Wanless also constructed, over large fields, pairwise orthogonal
families of cyclotomic orthomorphisms with any fixed list of least
indices~\cite[Theorem~6 and Corollary~1]{FW}. This gives a partial answer
to a problem of Evans~\cite[Problem~27]{Evans}, which asks which types
of orthomorphisms of $\F_p$ can be orthogonal to a nonlinear cyclotomic
orthomorphism of index $e$ with $1<e<p-1$ \cite[Problem~2]{FW}. Our
second theorem shows that orthogonality to a fixed family leaves many
choices even when the index of the new maps grows with $q$.

\begin{theorem}\label{h:mates}
For every sufficiently large odd prime power $q=3d+1$ the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Some three pairwise orthogonal normalized orthomorphisms of least
indices $1,2,2$ have $q^{\Omega(q)}$ distinct common mates of least
index $d$.
\item Some normalized orthomorphism of least index two admits
$q^{\Omega(q)}$ ordered extensions by four normalized orthomorphisms of
least index $d$ in which all five maps are pairwise orthogonal.
\end{enumerate}
\end{theorem}

Theorem~\ref{h:mates} is the case $(h,e,k)=(6,3,2)$ of
Theorems~\ref{th:6} and~\ref{th:7}, which allow any subgroup orders
satisfying explicit character-sum inequalities. In these theorems all
the changes lie in a prescribed coset of a subgroup of $F^*$, and a
completed family determines the changes that produced it.

\subsection{Maximally nonassociative quasigroups}

A \emph{quasigroup} is a set with a binary operation $*$ whose left and
right translations are bijections, so that its multiplication table is a
Latin square. Following Dr\'apal and Wanless~\cite{DW}, we call a
quasigroup \emph{maximally nonassociative} if it is idempotent and
$(x*y)*z=x*(y*z)$ holds only when $x=y=z$. The quasigroup of order one
is maximally nonassociative, and there is none of order $2$ to
$8$~\cite[\S1]{DW}. Dr\'apal and Wanless~\cite[Theorem~1.1]{DW}
constructed one at every order $n\ge9$ except possibly
\[
 n\in\{11,12,15,40,42,44,56,66,77,88,90,110\}
\]
and the orders $n=2p$ and $n=2pr$ with $p,r$ odd primes and $p\le r<2p$.
Their constructions come from quadratic orthomorphisms of prime fields
and from products. They wrote that they ``suspect that maximally
nonassociative quasigroups of orders $2p_1$ and $2p_1p_2$ will exist for
all large enough primes $p_1,p_2$''~\cite[\S1, p.~502]{DW}. We prove this
for all primes, except at five orders $2p$, and determine the spectrum up
to thirteen orders.

\begin{theorem}\label{h:spectrum}\label{th:15}
A maximally nonassociative quasigroup of order $n$ exists for every
integer $n\ge9$ except possibly the thirteen orders
\[
 10,\ 11,\ 12,\ 14,\ 15,\ 26,\ 34,\ 38,\ 40,\ 42,\ 44,\ 56,\ 77.
\]
In particular, one exists at every order greater than $77$.
\end{theorem}

Our constructions give every order $2pr$ with $p\le r<2p$ odd primes and
every order $2p$ other than $10$, $14$, $26$, $34$ and $38$. Two of them,
of orders $18$ and $22$, also give the orders $66=22\cdot3$,
$88=22\cdot4$, $90=18\cdot5$ and $110=22\cdot5$ of the finite list by the
product construction of Dr\'apal and Wanless~\cite[Corollary~2.4]{DW},
which multiplies an order $n$ by an integer $m$ with $3\le m\le n$. The
other eight undecided orders are the rest of that list. Our product
construction removes the condition $m\le n$.

\begin{theorem}\label{h:product}\label{res:G3:3}
If a maximally nonassociative quasigroup of order $n>1$ exists, then one of
order $mn$ exists for every integer $m\ge3$.
\end{theorem}

At the five undecided orders $2p$ we prove necessary conditions. The next
one holds for every table of order ten. For a set
$S$ of symbols write $e(S)$ for the number of cells of $S\times S$ whose
entry lies outside $S$.

\begin{proposition}\label{th:15a}\label{res:H4:main}
Let $S$ be a five-element subset of a maximally nonassociative
quasigroup of order ten. Then $7\le e(S)\le18$.
\end{proposition}

At orders $10$ and $14$ a maximally nonassociative quasigroup has no
automorphism other than the identity (Lemma~\ref{res:G7:3}), and at order
ten it has no anti-automorphism (Lemma~\ref{res:H1:2}). At orders $26$,
$34$ and $38$, an automorphism of prime order $p=n/2$ forces the
automorphism group to be cyclic of order $p$ and forces every pair of
distinct elements to generate the quasigroup (Lemma~\ref{res:H3:2}). At
order $26$ such an automorphism cannot coexist with an anti-automorphism
(Lemma~\ref{res:H3:5}). We also show that several natural ways of
building an example at these orders cannot succeed, and we prove a
necessary condition valid at every even order (Lemma~\ref{res:H5:1}).

\subsection{Method}

For the orthomorphisms we apply the method developed in~\cite{AP}, which
counts field elements at which several multiplicative characters take
prescribed values and turns such counts into families of changes that can
be made independently of one another. We change several functions at once on an affine
copy $z+\lambda H$ of a multiplicative subgroup $H$. If the difference of
the slopes of any two functions after the change is an $H$-multiple of
their difference before it, the image of the copy under the difference
of the two functions does not change, so every
pairwise difference stays a permutation. Making one value of the new
slope occur on exactly one coset of a subgroup $K$ fixes the least index.
The character counts supply linearly many
disjoint such changes, any subset of which may be performed, and the number of distinct outcomes
follows by bounding how many sequences of changes produce the same
family.

For the quasigroups we place copies of maximally nonassociative
quasigroups on the vertical columns over finitely many abscissae in a
plane over $\F_q$, and small quasigroups on the labels of the
non-vertical lines. Every associative triple then projects to an
associative word in the labels, and interpolation along lines turns each
such word into a polynomial condition on the abscissae. For the field
operations of Dr\'apal and Wanless, which have only two slopes, these
conditions reduce to two forbidden cross-ratios, so a choice of abscissae
exists once $q$ is large in terms of the number of labels. This gives all
orders above $1934$. The finite range is covered by the same
interpolation with explicit abscissae, by the product construction of
Theorem~\ref{h:product}, by joins of several quasigroups at a
common point, by blocks with a short block, by disjoint transversals, and by tables
with a regular group action. Each construction reduces maximal
nonassociativity to a finite list of conditions on its data, and each
finite list is checked by a program in the
repository~\cite{code}. The restrictions at the undecided orders combine
counting arguments in Latin squares with exhaustive searches over
explicitly normalized partial tables.

\subsection{Relation to previous work}

Theorem~\ref{h:linear} completes the classification of Fear and
Wanless~\cite[Theorem~11]{FW}. Fear and Wanless use local changes of
a linear orthomorphism on a few cyclotomy classes of index
$(q-1)/2$~\cite[Lemma~7]{FW}, treat fixed lists of
indices over large fields~\cite[Theorem~6 and Corollary~1]{FW}, and give
lower bounds for the number of orthomorphisms~\cite[Theorem~8]{FW}. In
Theorems~\ref{th:6} and~\ref{th:7} the indices may grow with $q$, the
changes lie in a common prescribed region, and the changes can be
recovered from the resulting maps up to a bounded number of choices
each. Bors and Wang~\cite[Theorem~1.1.2]{BW} treat
simultaneous conditions on cyclotomic mappings of fixed index.

The quasigroup constructions build on the quadratic orthomorphisms and the
product construction of Dr\'apal and Wanless~\cite{DW}. Their two-slope
operations over prime fields~\cite[Theorems~4.3 and~4.6]{DW} are the
columns of our interpolation, and Theorem~\ref{h:product} removes the
condition $m\le n$ from their product construction~\cite[Corollary~2.4]{DW}.

This paper was generated by AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math. The programs that carry out the finite checks
are in the repository~\cite{code}; the text names each program
by its path there.

\subsection{Organization}

Section~\ref{sec:orth} constructs orthomorphisms of prescribed least
index and proves Theorems~\ref{h:FW}, \ref{h:linear} and~\ref{h:mates}.
Sections~\ref{sec:10} and~\ref{sec:G} give the constructions of maximally
nonassociative quasigroups, including Theorem~\ref{h:product}, and
Section~\ref{sec:B2} assembles them into the proof of
Theorem~\ref{h:spectrum}. Section~\ref{sec:H} proves the
restrictions at the undecided orders, including
Proposition~\ref{th:15a}, and Section~\ref{sec:open} collects the
questions that remain open.

Throughout, $F\coloneqq\F_q$. Multiplicative characters of $F^*$ are
extended to $F$ by zero, and $\chi$ denotes the quadratic character of an odd
finite field. The group $F^*$ is cyclic~\cite[Theorem~2.8]{LN}, so for each
$k\mid q-1$ it has exactly one subgroup of index $k$, the kernel of a
character of exact order $k$. Objects are counted as labelled objects.

\section{Orthomorphisms with prescribed least index}\label{sec:orth}

We construct normalized orthomorphisms of a prescribed least index together with prescribed mates. The index is read off from the multiplicative symmetries of the slope function, which we determine exactly in every construction.

Normalized orthomorphisms of $F=\F_q$, mates and the least index are as defined in the introduction. In a family of maps, which we call columns, we include the zero map and the identity as \emph{test columns}. The conditions that a column be an orthomorphism then become conditions on its differences with the tests, and the tests are not counted as mates. The \emph{slope} of a map $\theta$ with $\theta(0)=0$ is the function $x\mapsto\theta(x)/x$ on $F^*$, and
\[
 S(\theta)\coloneqq\{\lambda\in F^*:\theta(\lambda x)=\lambda\theta(x)\text{ for all }x\in F\}
\]
is the stabilizer of the slope under multiplication. The slope is constant on the cosets of a subgroup exactly when the subgroup lies in $S(\theta)$. Since $F^*$ is cyclic, the subgroups contained in $S(\theta)$ are exactly those whose order divides $|S(\theta)|$, so the least index of $\theta$, the least index of a subgroup on whose cosets the slope is constant~\cite[\S1]{FW}, equals $[F^*:S(\theta)]$.

\begin{lemma}\label{res:D2:criterion}
Let $\theta\colon F\to F$ fix zero, suppose $|S(\theta)|=e$, and suppose that $\theta-c\,\id$ is bijective for $c=0,1,a$, where $a\notin\{0,1\}$. Then $\theta$ is a normalized orthomorphism of least index $(q-1)/e$ with mate $x\mapsto ax$.
\end{lemma}

\begin{proof}
The cases $c=0,1$ make $\theta$ a normalized orthomorphism, and the case $c=a$ makes it orthogonal to $x\mapsto ax$, which is an orthomorphism because $a\ne0,1$. The least index is $[F^*:S(\theta)]=(q-1)/e$ by definition.
\end{proof}

Two observations determine $S(\theta)$ in our constructions. If $\theta(x)=\beta x+b(x)$ with $\beta\in F$, then $S(\theta)=S(b)$, and each $\lambda\in S(b)$ satisfies $\lambda b(F)=b(F)$ because $x\mapsto\lambda x$ is onto. If instead $K\subseteq S(\theta)$ for a subgroup $K$ and some value of the slope is taken on exactly one coset $vK$, then every $\lambda\in S(\theta)$ maps this fiber to itself, so $\lambda v\in vK$ and $S(\theta)=K$.

\subsection{Linear mates}\label{sec:82}\label{aux:D2}

We prove Theorem~\ref{h:linear}. Fear and Wanless~\cite[\S4, Theorem~11 and the conjecture after it]{FW} left its two families of pairs $(q,d)$ as the possible exceptions to the existence of an orthomorphism of least index $d$ with a linear mate, and we construct one in each case. Prime fields of order $2d+1$ are handled by an explicit odd function, and the other fields by translations on cosets of a subspace or of a subgroup orbit.

\begin{lemma}\label{res:D2:2}
Let $d\ge7$ be odd and $n\coloneqq2d+1$. There is an odd function $b\colon\Z/n\Z\to\Z/n\Z$ with image $\{0,\pm1,\pm2\}$ such that the three maps
\[
 \phi_t(x)\coloneqq x+t\,b(x),\qquad t=1,-1,2,
\]
are permutations.
\end{lemma}

\begin{proof}
Put $b(0)=0$ and $b(-i)=-b(i)$ for $1\le i\le d$. Start the list $b(1),\ldots,b(d)$ with the following prefix of length $L$:
\[
\begin{array}{c|c|c}
d\bmod4&L& (b(1),\ldots,b(L))\\ \hline
3&3&(-2,1,-1)\\
1&5&(2,0,-2,1,-1).
\end{array}
\]
Append $\ell\coloneqq(d-L)/4\ge1$ copies of $(2,0,-2,0)$, and then change the last entry $b(d)$ from $0$ to $1$. The image is as stated.

For a residue $y$ let $[y]\in\{0,\ldots,d\}$ be its representative up to sign. Each $\phi_t$ is odd and fixes zero, so it suffices that $[\phi_t(i)]$, $1\le i\le d$, take each of the values $1,\ldots,d$ once. On the prefix direct substitution gives the ordered lists
\[
\begin{array}{c|c|c|c}
L&t=1&t=-1&t=2\\ \hline
3&(1,3,2)&(3,1,4)&(3,4,1)\\
5&(3,2,1,5,4)&(1,2,5,3,6)&(5,2,1,6,3).
\end{array}
\]
Write $j_i\coloneqq L+1+4i$ for $0\le i<\ell$, so that $j_{\ell-1}=d-3$. In each block the positions $j_i+1$ and $j_i+3$ are fixed points, except for the final position $d$. For $t=1$ the positions $j_i$ and $j_i+2$ exchange their values, and $[\phi_1(d)]=[d+1]=d$. This settles $t=1$.

For $t=-1$ and for $t=2$, the two values at $j_i$ and $j_i+2$ are $j_i-2$ and $j_i+4$ in some order. The first equals $j_{i-1}+2$ for $i>0$ and $L-1$ for $i=0$, and the second equals $j_{i+1}$ for $i<\ell-1$ and $d+1\equiv-d$ for $i=\ell-1$. Relative to the inputs, the values up to sign on the blocks therefore lose $j_0=L+1$ and $j_{\ell-1}+2=d-1$ and gain $L-1$ and $d$. The prefix replaces $L-1$ by $L+1$, and the final position replaces $d$ by $d-1$, since $[d-1]=[d+2]=d-1$. These changes cancel exactly, also when $\ell=1$.
\end{proof}

\begin{lemma}\label{res:D2:3}
Let $q=2d+1$ be prime with $d\ge7$ odd. Then $\theta(x)\coloneqq(x+b(x))/2$, with $b$ as in Lemma~\ref{res:D2:2}, is a normalized orthomorphism of $F$ of least index $d$ with mate $x\mapsto x/4$.
\end{lemma}

\begin{proof}
Identify $F$ with $\Z/q\Z$. Then
\[
 \theta=\tfrac12\phi_1,\qquad \theta-\id=-\tfrac12\phi_{-1},\qquad
 \theta-\tfrac14\id=\tfrac14\phi_2
\]
are permutations, and $1/4\notin\{0,1\}$ because $q>5$. Oddness of $b$ gives $\{\pm1\}\subseteq S(\theta)=S(b)$. Every $\lambda\in S(b)$ maps $b(F)$ onto itself, so $\lambda=\lambda\cdot1$ lies in $\{\pm1,\pm2\}$. The choices $\pm2$ send $2$ to $\pm4$, which is outside the image because $q\ge15$. Hence $|S(\theta)|=2$, and Lemma~\ref{res:D2:criterion} applies with $e=2$.
\end{proof}

\begin{lemma}\label{res:D2:4}
Let $K\le F^*$ be a subgroup, let $E\subseteq F$ be a subfield containing $K$, and let $0,1,a,\beta$ be pairwise distinct elements of $F$. Suppose that the $E$-linear span
\[
 \Lambda\coloneqq\spn_E\{1/\beta,\,1/(\beta-1),\,1/(\beta-a)\}
\]
is a proper subspace of $F$. Then there is a normalized orthomorphism of $F$ of least index $(q-1)/|K|$ with mate $x\mapsto ax$.
\end{lemma}

\begin{proof}
Choose $\zeta\notin\Lambda$, and define $b(x)\coloneqq\kappa$ for $x\in\kappa\zeta+\Lambda$ with $\kappa\in K$, and $b(x)\coloneqq0$ elsewhere. These cosets avoid zero and are pairwise disjoint, because $\kappa\zeta\in\Lambda$ or $(\kappa-\kappa')\zeta\in\Lambda$ with $\kappa\ne\kappa'$ would give $\zeta\in\Lambda$ after division by a nonzero element of $E$. Multiplication by $g\in K$ maps $\kappa\zeta+\Lambda$ onto $g\kappa\zeta+\Lambda$, so $K\subseteq S(b)$. Conversely $b(F)=\{0\}\cup K$, so every element of $S(b)$ sends $1$ into $K$, and $S(b)=K$.

Set $\theta(x)\coloneqq\beta x+b(x)$, so that $S(\theta)=K$. For $c=0,1,a$ the map $x\mapsto(\theta(x)-cx)/(\beta-c)$ is the identity off the chosen cosets and the translation by $\kappa/(\beta-c)\in\Lambda$ on $\kappa\zeta+\Lambda$. It is therefore a bijection, and Lemma~\ref{res:D2:criterion} applies.
\end{proof}

Lemma~\ref{res:D2:4} applies to the nonprime fields of order $2d+1\equiv3\pmod4$ with $d>50$. Write $q=p^\nu$ with $\nu>1$, and take $E=\F_p$ and $K=\{\pm1\}$. For $p\ge5$ take $a=2$ and $\beta=3$, so that $\Lambda=E\ne F$. For $p=3$ the bound $q>101$ and the oddness of $\nu$ give $\nu\ge5$, and we take $a=-1$ and any $\beta\notin E$, so that $\dim_E\Lambda\le3<\nu$. In both cases the least index is $(q-1)/2=d$.

Lemma~\ref{res:D2:4} also applies to the even fields of order $3d+1$ with $d>50$. Here $q=2^\nu$ with $3\mid 2^\nu-1$, so $\nu$ is even and $E\coloneqq\{x:x^4=x\}$ is the subfield of order four. Take $K=E^*$, of order three, and let $a,\beta$ be the two elements of $E\setminus\{0,1\}$. Then $\Lambda=E\ne F$ because $q>151$, and the least index is $(q-1)/3=d$.

\begin{lemma}\label{res:D2:5}
Suppose that $q$ is odd, $3\mid q-1$ and $q>37$. There is a normalized orthomorphism of $F$ of least index $(q-1)/3$ with a linear mate.
\end{lemma}

\begin{proof}
Let $K$ and $H$ be the subgroups of $F^*$ of orders three and six. Choose distinct $u_0,u_1,u_*\in H\setminus\{1\}$ and put
\[
 \beta\coloneqq\frac{1-u_1}{u_0-u_1},\qquad \beta'\coloneqq u_0\beta,\qquad a\coloneqq\frac{\beta'-u_*\beta}{1-u_*}.
\]
Then $\beta\ne0$, $\beta'\ne\beta$, and $\beta'-c=u_c(\beta-c)$ for $c=0,1,a$, with labels $u_0,u_1,u_*$ respectively; for $c=1$ this is the identity $(u_0-u_1)\beta=1-u_1$. None of these $c$ equals $\beta$, since that would give $\beta'=\beta$, and the three values of $c$ are distinct because each determines its label $(\beta'-c)/(\beta-c)$. In particular $a\notin\{0,1\}$.

Choose $z\ne0$ such that the six elements $z+w$, $w\in H$, are nonzero and lie in distinct $K$-cosets. Besides $0$ and the six values $-w$, each of the $\binom62$ pairs $w\ne w'$, taken in a fixed order, and each $\kappa\in K\setminus\{1\}$ excludes at most one $z$, through $(1-\kappa)z=\kappa w'-w$. At most $1+6+2\binom62=37$ elements are excluded, so $z$ exists.

Define $\theta(\kappa(z+w))\coloneqq\kappa(\beta z+\beta'w)$ for $\kappa\in K$ and $w\in H$, and $\theta(x)\coloneqq\beta x$ elsewhere. This is well defined, fixes zero and commutes with multiplication by $K$. On the modified points
\[
 \frac{\theta(\kappa(z+w))-c\,\kappa(z+w)}{\beta-c}=\kappa(z+u_cw)\qquad(c=0,1,a),
\]
so each of these normalized differences permutes the modified set, because $u_cH=H$, and fixes its complement. The modified slopes $(\beta z+\beta'w)/(z+w)$ differ from $\beta$ because $(\beta'-\beta)w\ne0$, and two of them coincide only if $z(\beta'-\beta)(w-w')=0$, that is, $w=w'$. Each modified slope is therefore taken on exactly one $K$-coset, so $S(\theta)=K$ and Lemma~\ref{res:D2:criterion} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{h:linear}]
Let $q=2d+1\equiv3\pmod4$, so that $d$ is odd. For prime $q$, Lemma~\ref{res:D2:3} gives the orthomorphism with mate $x\mapsto x/4$ for every odd $d\ge7$, and for nonprime $q$ the first application of Lemma~\ref{res:D2:4} gives it. Let $q=3d+1$. For even $q$ the second application of Lemma~\ref{res:D2:4} gives the orthomorphism, and for odd $q$ Lemma~\ref{res:D2:5} gives it, since $q>151$. In every case the least index is $d$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{h:FW}]
By~\cite[Theorem~11]{FW} the orthomorphism exists for every pair $(q,d)$ outside the ten listed pairs and the two families of Theorem~\ref{h:linear}, and it does not exist at the ten listed pairs. Theorem~\ref{h:linear} gives it in the two families.
\end{proof}

\subsection{Simultaneous trades}\label{sec:5}

We now change several columns at once on a common set of inputs, in such a way that every selection of the changes is admissible, and we count the outcomes by the principle of independent changes of~\cite[\S4]{AP}. For a family of columns the sites are the points $x\in F$, the record at $x$ is the tuple of column values, and the projections are the pairwise differences of columns, whose prescribed multisets say that these differences are bijective. A \emph{trade} on a nonempty support $S$ changes the record at every site of $S$ and preserves on $S$ the multiset of each projection.

We specify the changes of the columns by a table of slopes. Each trade acts on a union of disjoint multiplicative translates of affine copies of a subgroup $H$, and the ratios of differences of slopes decide whether each pair of columns keeps its set of differences on such a copy.

\begin{lemma}\label{th:5}
Let $H,K,U\le F^*$ have orders $h\ge3$, $e$ and $(q-1)/k$, respectively, where $k>1$ and $K\le U$. Fix a coset $V$ of $U$ and a set of $B$ prohibited nonzero sites. Suppose that $s$ base columns fix zero, include the two tests and have bijective pairwise differences, and that on $V$ the $i$th column is $x\mapsto a_i x$.

Let $(a_i,b_i)$ be a table with test rows $(0,0)$ and $(1,1)$. Call a column \emph{moving} if $b_i\ne a_i$ and \emph{stationary} otherwise. Assume that at least one column moves, that every moving column is linear on all of $F$, and that
\begin{equation}\label{eq:m:6}
 a_i\ne a_j,\qquad \frac{b_i-b_j}{a_i-a_j}\in H\qquad(i\ne j).
\end{equation}
Fix an integer $r\ge1$ and suppose that for $0\le j<r$ both of the quantities
\begin{equation}\label{eq:m:7}
\begin{aligned}
 A_j&\coloneqq q/k^{h-1}-h(\sqrt q+1)-1-(e-1)h(h-1)-jh,\\
 D_j&\coloneqq (q-1)/k-ehB-jeh^2
\end{aligned}
\end{equation}
are positive. Then there are $r$ disjoint trades, each supported on a packet of $eh$ sites in $V$ avoiding the prohibited sites, such that any subset of them may be performed simultaneously on all moving columns. Every pairwise difference remains bijective, and for every nonempty subset each moving column has least index $(q-1)/e$. As the packets vary, performing all $r$ trades gives at least
\begin{equation}\label{eq:m:8}
 \frac{\prod_{j<r}\lceil A_j\rceil\lceil D_j\rceil}{(eh)^r r!}
\end{equation}
distinct ordered completions, distinguishable already on any one designated moving column.

Alternatively, put $W(u)\coloneqq q/k^u-u(\sqrt q+1)$ and suppose that for $0\le j<r$ the quantities
\begin{equation}\label{eq:m:8a}
 N_j\coloneqq(q-1)\bigl[W(h)-1-(e-1)h^2-ehB-j(e^2+1)h^2\bigr]
\end{equation}
are positive. The same conclusions hold with numerator $\prod_{j<r}\lceil N_j\rceil$ in \eqref{eq:m:8}.

Under either set of bounds, if only the table is given, the stationary nontest columns may be taken linear. Alternatively, any selected stationary nontest columns may be given least index $k$, provided $W(s-1)>1$ when the selection is nonempty.
\end{lemma}

\begin{proof}
Write $z=\lambda t$ with $\lambda,t\in F^*$. A packet consists of the $e$ blocks $\kappa(z+\lambda H)$, $\kappa\in K$, which we require to be disjoint and contained in $V$. On these blocks set
\begin{equation}\label{eq:m:9}
 f_i\bigl(\kappa(z+\lambda w)\bigr)\coloneqq\kappa(a_i z+b_i\lambda w)
 \qquad(w\in H).
\end{equation}
The change at this site is $\kappa(b_i-a_i)\lambda w$, which is nonzero exactly for the moving columns. For each pair $i,j$ the set of differences on the block becomes
\[
 \kappa\bigl((a_i-a_j)z+(b_i-b_j)\lambda H\bigr).
\]
By \eqref{eq:m:6} we have $(b_i-b_j)H=(a_i-a_j)H$, so this is the old image of the block. The old difference was bijective, so these images and the image of the untouched sites partition $F$. Thus every selection of disjoint packets preserves all the required permutations.

We count packets in two ways. In both we also require the quotients $z/(\lambda w)$, $w\in H$, to differ from those of earlier packets, which will separate the new slope fibers.

For \eqref{eq:m:7} we choose the shape $t$ first. We require $t+w\ne0$ and $(t+w)/(t+1)\in U$ for every $w\in H$. For a character $\psi$ with kernel $U$ these are the strict prescriptions of the value one on
\[
 (T+w)(T+1)^{k-1},\qquad w\in H\setminus\{1\}.
\]
Each of these polynomials has a simple root $-w$ that is a root of none of the others, so this pattern is compatible and $N=0$ in~\cite[Lemma~3.2]{AP}, and together they have $h$ distinct roots. That lemma gives at least $q/k^{h-1}-h(\sqrt q+1)$ choices before deletions. We delete zero and every solution of
\[
 t+w=\kappa'(t+w'),\qquad \kappa'\in K\setminus\{1\},\quad w,w'\in H,\quad w\ne w'.
\]
Each such choice has one solution, and equality with $w=w'$ is already excluded by $t+w\ne0$. These deletions make the blocks of a packet disjoint. The set of quotients is $tH$, so we also delete the $H$-coset of each of the $j$ previous shapes. At least $A_j$ choices remain.

For each surviving $t$ there are $(q-1)/k$ scales $\lambda$ with $\lambda(t+1)\in V$, and then all blocks lie in $V$ because $K\le U$. Each prohibited site excludes at most $eh$ scales, one for each choice of $\kappa$ and $w$. An intersection with a previous packet of shape $t'$ and scale $\nu$ requires
\[
 \lambda=\nu\kappa'\frac{t'+w'}{t+w},\qquad \kappa'\in K,\quad w,w'\in H,
\]
so each previous packet excludes at most $eh^2$ scales. At least $D_j$ scales remain for each shape.

For \eqref{eq:m:8a} we fix any of the $q-1$ scales first. The $h$ distinct shifts in the conditions $z+\lambda w\in V$ give at least $W(h)$ centers $z$ by \cite[Corollary~3.3]{AP}. We delete zero, at most $(e-1)h^2$ centers for intersections between blocks, and at most $ehB$ for prohibited sites. Each earlier packet has $eh$ sites, each excluding at most $eh$ centers. Equality of a new quotient $z/(\lambda w)$ with an earlier one excludes at most $h^2$ further centers per packet, since each comparison determines $z$. Summing over the scales gives \eqref{eq:m:8a}.

For a moving column the slope at a changed site is
\[
 \frac{f_i(\kappa(z+\lambda w))}{\kappa(z+\lambda w)}
 =a_i+\frac{b_i-a_i}{1+z/(\lambda w)}.
\]
It differs from the unchanged slope $a_i$. Within a packet the quotients are distinct because $z\ne0$, and across packets they are distinct by construction. Each new slope is therefore taken on exactly one $K$-coset, obtained by varying $\kappa$. The slope is $K$-invariant, so for any nonempty selection the stabilizer is exactly $K$.

We count the completions by recovering their packets from one designated moving column. Its changed sites are those with $f_i(x)\ne a_i x$. At such a site we recover
\[
 v\coloneqq\frac{f_i(x)-a_i x}{b_i-a_i}=\kappa\lambda w,
 \qquad u\coloneqq x-v=\kappa z,
\]
and the packet containing $x$ is $K(u+vH)$. Repeating this on the remaining changed sites recovers the partition into packets. At a fixed representative of each packet there are at most $eh$ choices of $(\kappa,w)$, each determining $z=u/\kappa$ and $\lambda=v/(\kappa w)$. Including the order of construction, each completion has at most $(eh)^r r!$ histories. Theorem~4.1(3) of~\cite{AP} gives \eqref{eq:m:8} from the separate counts of shapes and scales, and the joint count gives the alternative numerator, as in~\cite[Corollary~4.2]{AP} with $d=eh$. For a fixed packing the $2^r$ selections are distinct because every trade changes every moving column on its own nonempty support.

It remains to construct the base columns when only the table is given. Start with the linear maps $a_i\id$. For each selected stationary column use the slope $a_i$ on $V$ and a different slope $c_i$ on $F^*\setminus V$, with value zero at zero, and put $c_j=a_j$ for all columns not selected. Choose the outside slopes of the selected columns successively, requiring
\[
 \psi(c_i-c_j)=\psi(a_i-a_j)
\]
for every $j$ whose outside slope is already fixed. The prescribed values are nonzero, so the outside slopes remain pairwise distinct. There are at most $s-1$ distinct shifts at each choice, so by \cite[Corollary~3.3]{AP} and $W(s-1)>1$ we can also exclude $a_i$. For every pair the two multipliers of the difference now send $V$ into the same coset of $U$. The outside multiplier therefore maps the complement of $V$ onto the complement of the image of $V$, and the difference is bijective. In each selected column the fiber of $a_i$ is exactly $V$, with stabilizer $U$, so these columns have least index $k$ and satisfy all base conditions.
\end{proof}

For fixed $h,e,k$ and $B=o(q)$, the first count gives $q^{\Omega(q)}$ completions along fields satisfying the subgroup hypotheses. Indeed, take $r=\lfloor\varepsilon q\rfloor$ with
\[
 0<\varepsilon<\min\left\{\frac{1}{2hk^{h-1}},\frac{1}{2keh^2}\right\}.
\]
Both quantities in \eqref{eq:m:7} are then $\gg q$ uniformly in $j<r$, while $r!\le q^r$. The alternative count gives a lower bound of the same order for sufficiently small fixed $\varepsilon$, since then $N_j\gg q^2$. For growing parameters the positivity conditions in \eqref{eq:m:7} or \eqref{eq:m:8a} apply directly.

\subsection{Orthogonal families}

We first keep one orthomorphism fixed and vary all its mates on a common support. When $h$ is even, inversion on $H$ gives a table in which only the two tests and the fixed orthomorphism are stationary.

\begin{theorem}\label{th:6}
Assume the hypotheses on $H,K,U,V,B,r$ and the positivity conditions \eqref{eq:m:7} of Lemma~\ref{th:5}. Suppose that $h\ge4$ is even and
\begin{equation}\label{eq:m:10}
 q/k^h-h(\sqrt q+1)>1.
\end{equation}
There is a fixed orthomorphism of least index $k$ with at least \eqref{eq:m:8} ordered $(h-2)$-tuples of orthomorphisms of least index $(q-1)/e$ such that each tuple together with the fixed map is pairwise orthogonal. All members of a tuple differ from their respective fixed linear seeds on the same $reh$ sites in $V$, avoiding the prohibited sites.
\end{theorem}

\begin{proof}
Since $H$ has even order, $F$ is odd and $-1\in H$. For $u\in H$ put
\[
 a_u\coloneqq(1-u)/2,\qquad b_u\coloneqq(1-u^{-1})/2.
\]
The indices $u=1,-1$ give the two tests, and these are the only stationary columns among the $u$-columns, since $a_u=b_u$ is equivalent to $u^2=1$. For $u\ne v$ the ratio $(b_u-b_v)/(a_u-a_v)$ equals $-1/(uv)\in H$. Add a stationary column with $a_*=b_*=c\coloneqq1/2$. Its ratio of differences with the $u$-column is $1/u^2\in H$.

To give this last column index $k$, take a character $\psi$ with kernel $U$ and choose $y\ne c$ with
\[
 \psi(y-a_u)=\psi(c-a_u)\qquad(u\in H).
\]
The $h$ shifts are distinct and the prescribed values are nonzero, so by \cite[Corollary~3.3]{AP} and \eqref{eq:m:10} a solution exists even after deleting $c$. Define $g(x)\coloneqq cx$ on $V$ and $g(x)\coloneqq yx$ elsewhere. For each $u$ the two nonzero multipliers of $g-a_u\id$ lie in the same $U$-coset, so either sends $V$ to the same image, and the piecewise difference permutes $F^*$ and fixes zero. The fiber of $c$ in the slope of $g$ is exactly $V$, with stabilizer $U$. Lemma~\ref{th:5}, with $g$ fixed and the linear seeds $a_u\id$ for $u\in H$, completes the proof.
\end{proof}

We next vary a single column, which lets the fixed mates have different least indices. Fix distinct $u,v\in H\setminus\{1\}$ and put
\[
 a\coloneqq\frac{1-v}{u-v},\qquad a'\coloneqq ua,\qquad
 C\coloneqq\left\{\frac{a'-wa}{1-w}:w\in H\setminus\{1\}\right\}.
\]
Then $a'-1=v(a-1)$, and $a,a'$ are distinct and lie outside $\{0,1\}$. Cross multiplication shows that $C$ has $h-1$ elements because $a'\ne a$, the choices $w=u,v$ give $0,1$, and neither $a$ nor $a'$ lies in $C$. The element of $C$ corresponding to $w$ satisfies $(a'-c)/(a-c)=w$, so the moving row $(a,a')$ and the stationary rows $(c,c)$, $c\in C$, satisfy \eqref{eq:m:6}.

\begin{theorem}\label{th:7}
Assume the subgroup hypotheses and the positivity conditions \eqref{eq:m:7} of Lemma~\ref{th:5}, with $h\ge4$. Let $k_1,\ldots,k_{h-3}$ be divisors of $k$, allowing $1$, and let $m$ be the number of them greater than one. If $m>0$, assume
\begin{equation}\label{eq:m:11}
 q/k^{h+m-2}-(h+m-2)(\sqrt q+1)>1.
\end{equation}
There is a fixed pairwise orthogonal family of orthomorphisms with these least indices and at least \eqref{eq:m:8} distinct common mates of least index $(q-1)/e$. Each common mate differs from a single fixed linear seed only inside $V$ and at no prohibited site.
\end{theorem}

\begin{proof}
Assign the elements of $C\setminus\{0,1\}$ bijectively to the prescribed indices. The columns of index one are linear, and we order the others first, with slopes $c_1,\ldots,c_m$ and indices $k_1,\ldots,k_m$. Write $V=x_0U$ and let $U_i$ be the subgroup of index $k_i$, so that $U\le U_i$ because $k_i\mid k$. Give the $i$th nonlinear column $g_i$ the slope $c_i$ on $x_0U_i$ and a slope $y_i\ne c_i$ elsewhere on $F^*$, and set $g_i(0)=0$.

For a character $\psi$ with kernel $U$, choose the $y_i$ successively subject to
\[
\begin{aligned}
 \psi(y_i-c)&=\psi(c_i-c) &&\bigl(c\in(C\setminus\{c_i\})\cup\{a\}\bigr),\\
 \psi(y_i-y_j)&=\psi(c_i-c_j) &&(j<i).
\end{aligned}
\]
All prescribed values are nonzero. Each earlier $y_j$ was chosen with $y_j\ne c_j$, so the earlier $y_j$ avoid $C\cup\{a\}$ and are pairwise distinct, and there are at most $(h-1)+(m-1)=h+m-2$ distinct shifts. \cite[Corollary~3.3]{AP} and \eqref{eq:m:11} allow the further deletion of $c_i$. The fiber of $c_i$ in the slope of $g_i$ is exactly $x_0U_i$, so $g_i$ has least index $k_i$.

On each $U$-coset the multiplier of the difference of two base columns lies in the same nonzero $U$-coset as the difference of their slopes on $V$. For two nonlinear columns the possible multipliers are
\[
 c_i-c_j,\qquad y_i-c_j,\qquad c_i-y_j,\qquad y_i-y_j,
\]
and the third case follows by negating both arguments in the prescription for $y_j-c_i$. The comparison with a linear column follows from the first line of prescriptions. Thus each domain coset has the same image as under the multiplier on $V$, these images partition $F^*$, and zero is fixed. All columns have their original slopes on $V$, so Lemma~\ref{th:5} applies to the moving column with seed $a\id$.
\end{proof}

The sets $x_0U_i$ in this proof need only contain $V$ and be unions of $U$-cosets, so they need not form a chain under inclusion, and the indices $k_i$ may be incomparable under divisibility. When all indices lie in $\{1,k\}$ one may instead use the stationary replacements of Lemma~\ref{th:5}, with $s=h$ in Theorem~\ref{th:7} or $s=h+1$ in Theorem~\ref{th:6}, and then either packet count is available under the condition $W(s-1)>1$.

\begin{proof}[Proof of Theorem~\ref{h:mates}]
Let $q=3d+1$ be an odd prime power and take $(h,e,k)=(6,3,2)$, with $V=U$ the squares and no prohibited sites. Since $6\mid q-1$, the subgroups $H$ and $K$ exist and $K\le U$. Take $r=\lfloor \varepsilon q\rfloor$ with $\varepsilon>0$ sufficiently small. By~\eqref{eq:m:7} both factors per step in~\eqref{eq:m:8} are then $\gg q$, while the denominator is $18^r r!\le(18q)^r$, so~\eqref{eq:m:8} is $q^{\Omega(q)}$. Conditions \eqref{eq:m:10} and \eqref{eq:m:11} hold for large $q$. Theorem~\ref{th:7} with indices $(1,2,2)$ gives three fixed pairwise orthogonal normalized orthomorphisms of least indices $1,2,2$ with $q^{\Omega(q)}$ common mates of least index $(q-1)/3=d$, which is part~(i). Theorem~\ref{th:6} gives a fixed normalized orthomorphism of least index two and $q^{\Omega(q)}$ ordered quadruples of normalized orthomorphisms of least index $d$, each forming with the fixed map a pairwise orthogonal family, which is part~(ii).
\end{proof}

The same multiplicity holds for two moving maps of least index $(q-1)/2$ with a fixed map of least index two when $(h,e,k)=(4,2,2)$ and $q\equiv1\pmod4$ is large. For $(h,e,k)=(6,2,3)$ and large $q\equiv7\pmod{12}$ we obtain four moving maps of least index $(q-1)/2$ with a fixed map of least index three, since $6\mid q-1$ and $2\mid(q-1)/3$. In all these examples every moving map can be kept fixed outside a prescribed coset.

Without the placement of the changes in a coset, one moving column with $h-3$ linear mates needs no character estimate, and a quadratic condition on the center already packs many changes.

\begin{proposition}\label{res:D12:1}\label{res:D11:1}
Let $H,K\le F^*$ have orders $h\ge4$ and $e$, let $a,a',C$ be as above, and put $B_0\coloneqq1+h+(e-1)h(h-1)$. Suppose that $q>B_0$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item There is a map $f$ fixing zero that differs from $x\mapsto ax$ at exactly $eh$ sites, such that $f-c\,\id$ is bijective for every $c\in C$. It is a normalized orthomorphism of least index $(q-1)/e$, orthogonal to the $h-3$ linear orthomorphisms $x\mapsto cx$, $c\in C\setminus\{0,1\}$.
\item Let $q$ be odd, let $\chi$ be the quadratic character and fix $\sigma\in\{\pm1\}$. Let $(g_j)$ be a finite family of maps $F\to F$ such that each $a\,\id-g_j$ is bijective and, for each $\kappa\in K$, each $g_j$ agrees on $\{x\ne0:\chi(x)=\chi(\kappa)\sigma\}$ with a linear map of slope in $C$. Put
\[
 n\coloneqq\max\left(0,\left\lceil\frac{q2^{-h}-h(\sqrt q+1)-B_0}{(e+1)h^2}\right\rceil\right).
\]
There are at least $2^n-1$ distinct maps $f$ of least index $(q-1)/e$ for which every $f-g_j$ and every $f-c\,\id$, $c\in C$, is bijective.
\end{enumerate}
\end{proposition}

\begin{proof}
A center $z\ne0$ is admissible if the $e$ blocks $\kappa(z+H)$, $\kappa\in K$, avoid zero and are pairwise disjoint. At most $h$ centers put zero in a block. A collision between two different blocks gives $z+w=\kappa'(z+w')$ with $\kappa'\in K\setminus\{1\}$ and $w,w'\in H$. For $w=w'$ this forces $z+w=0$, and otherwise it determines $z$. Together with $z=0$ at most $B_0$ centers are excluded, so an admissible center exists. Starting from $f(x)=ax$, change the packet at $z$ to
\[
 f\bigl(\kappa(z+w)\bigr)\coloneqq\kappa(az+a'w)\qquad(\kappa\in K,\ w\in H).
\]
For $c\in C$ the image of each block under $f-c\,\id$ changes from $\kappa((a-c)z+(a-c)H)$ to $\kappa((a-c)z+(a'-c)H)$, which is the same set because $(a'-c)H=(a-c)H$. The old images of the blocks were disjoint from each other and from the unchanged images, so every $f-c\,\id$ remains bijective. On a changed site the slope is $a+(a'-a)w/(z+w)$, which differs from $a$, so exactly $eh$ sites change, and which is injective in $w$ because $z\ne0$. The construction commutes with multiplication by $K$, and each changed slope is taken on exactly one $K$-coset, so $S(f)=K$. Since $0,1\in C$ and the elements of $C$ are distinct, this proves~(i).

For~(ii) we require in addition $\chi(z+w)=\sigma$ for all $w\in H$. These are $h$ distinct shifts, so \cite[Corollary~3.3]{AP} gives at least $q2^{-h}-h(\sqrt q+1)-B_0$ admissible centers with this property. The block $\kappa(z+H)$ then lies in $\{x:\chi(x)=\chi(\kappa)\sigma\}$, where each $g_j$ is linear with slope in $C$. On each block $f-g_j$ therefore has the same image as $a\,\id-g_j$, by the computation for~(i), and the bijectivity of $a\,\id-g_j$ carries over to $f-g_j$. To pack the changes, after selecting a center $z$ discard every center $z'$ with $z'+w'=\kappa'(z+w)$ for some $\kappa'\in K$ and $w,w'\in H$, at most $eh^2$ centers including $z$, and every $z'$ with $w/(z+w)=w'/(z'+w')$, equivalently $wz'=w'z$, at most $h^2$ more. Greedy selection yields $n$ centers. For any nonempty subcollection of the selected packets the supports are disjoint and, by the second deletion, every changed slope is still taken on a single $K$-coset. Hence $S(f)=K$ and all the required differences are bijective. Different subcollections change different sites, which gives $2^n-1$ distinct maps.
\end{proof}

The larger count~\eqref{eq:m:8} comes from varying both parameters of each packet and recovering the packets from a completion, rather than counting the subsets of a single packing as in Proposition~\ref{res:D12:1}.

\section{Gluing maximally nonassociative quasigroups}\label{sec:10}

This section builds maximally nonassociative quasigroups of large order from smaller ones. We glue quasigroups along the columns and affine graphs of a plane over a finite field, join several copies of one quasigroup at a common point, and take twisted products over a label quasigroup. In each case the associative triples of the glued operation project to associative words in the labels, and the constructions are arranged so that these words can be excluded by finitely many explicit tests.

\subsection{Maximally nonassociative quasigroups}\label{sec:mnq}

A \emph{quasigroup} is a nonempty set $Q$ with a binary operation $*$ for which every left translation $y\mapsto x*y$ and every right translation $y\mapsto y*x$ is a bijection of $Q$. For finite $Q$ this says that the multiplication table is a \emph{Latin square}, and we also call such an operation \emph{Latin}. A quasigroup is \emph{idempotent} if $x*x=x$ for all $x$. An idempotent quasigroup is \emph{maximally nonassociative}, an \emph{MNQ}, if
\[
 (x*y)*z=x*(y*z)\quad\Longleftrightarrow\quad x=y=z
\]
for all ordered triples $(x,y,z)\in Q^3$. The condition applies in particular to triples with $x=z\ne y$. The \emph{order} of $Q$ is $|Q|$. The quasigroup of order one is an MNQ, and there is no MNQ of order $2$ to $8$~\cite[\S1]{DW}. We call an integer $2pr$ \emph{balanced} if $p$ and $r$ are odd primes with $p\le r<2p$, including $p=r$.

We use two results of Dr\'apal and Wanless and compare our products with a third. The first describes the orders that remain open.

\begin{theorem}[{\cite[Theorem~1.1]{DW}}]\label{thm:DW}
An MNQ of order $n$ exists for every $n\ge9$, except possibly for $n\in\{11,12,15,40,42,44,56,66,77,88,90,110\}$ and for $n=2p_1$ or $n=2p_1p_2$ with odd primes $p_1\le p_2<2p_1$.
\end{theorem}

In particular, every odd integer $t\ge79$ is the order of an MNQ. The second result is a product construction, which Theorem~\ref{h:product} extends to multipliers larger than the order of the given MNQ.

\begin{theorem}[{\cite[Corollary~2.4]{DW}}]\label{thm:DWproduct}
If $n\ge m\ge3$ and an MNQ of order $n$ exists, then an MNQ of order $nm$ exists.
\end{theorem}

The third result supplies operations on finite fields of a special form. For a finite field $F$ of odd order and $a,b\in F$ put
\begin{equation}\label{eq:Qab}
 Q_{a,b}(u,v)\coloneqq u+\theta(v-u),\qquad
 \theta(e)=\begin{cases}ae,&e\text{ a square in }F\text{ (including }0),\\ be,&\text{otherwise}.\end{cases}
\end{equation}

\begin{theorem}[{\cite[Theorems~4.3 and~4.6]{DW}}]\label{thm:DWfield}
Let $F$ be a finite field of order $q$. If $q\equiv1\pmod4$, the characteristic of $F$ is not $5$ and $q\ne17$, then $Q_{a,1-a}$ is an MNQ on $F$ for some $a\in F$. If $q\equiv3\pmod4$, the characteristic of $F$ exceeds $19$ and $q\ne79$, then $Q_{a,4a}$ is an MNQ on $F$ for some $a\in F$.
\end{theorem}

Every product $Q_{a,b}(u,v)$ has the form $u+c(v-u)$ with $c$ in the two-element set $\{a,b\}$. This is what makes these operations useful for gluing: the conditions that interpolation imposes on a column then exclude only two slopes, whereas for an arbitrary MNQ on the column the conditions could exclude every slope other than $0$ and $1$.

\subsection{Interpolation on affine graphs}\label{aux:G1}

Let $F$ be a finite field of odd order $q$. We place $m$ full copies of $F$ and one partial copy on distinct vertical columns of the plane $F^2$, and multiply two points of different columns according to a label MNQ on the affine graph through them. Associativity of the result reduces to a finite list of tests on the abscissae of the columns.

Fix $m\ge1$, MNQs $P_m$ on $\{0,\ldots,m-1\}$ and $P_{m+1}$ on $\{0,\ldots,m\}$ (with no agreement required on their common domain), and an injection $s\colon\{0,\ldots,m\}\to F$. A \emph{word} assigns a label in $\{0,\ldots,m\}$ to each of six positions $x,y,z,a,b,w$. Its four \emph{rows} are
\begin{equation}\label{eq:G1:2}
 (x,y,a),\qquad(y,z,b),\qquad(a,z,w),\qquad(x,b,w);
\end{equation}
the first two positions of a row are its inputs and the third is its output. A word is \emph{admissible} if it is not constant and each row is a product in $P_m$ or in $P_{m+1}$, chosen independently for each row ($P_m$ only on its domain). We write $X=s(x)$, and similarly for the other capital letters, and call these the abscissae of the positions.

\begin{lemma}\label{th:14}\label{res:G1:1}\label{res:G2:1}
For each label $0\le d<m$ let $Q_d$ be an MNQ on $F$ in which every product has the form $u+c(v-u)$ for some $c\in C_d\subseteq F$, and suppose that an MNQ of order $t$ exists, where $1\le t\le q$. Assume the following two tests hold for every admissible word.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If no row is constant, then
\begin{equation}\label{eq:G1:3}
 (W-A)(B-X)(Z-Y)\ne(W-X)(B-Y)(Z-A).
\end{equation}
\item If a row is constant, with label $d$, put $D=s(d)$. Let $L_1,L_2,L_3$ be the other rows through its first input, its second input and its output, respectively, and let $U,V,H$ be the abscissae at the positions $L_1\cap L_2$, $L_2\cap L_3$, $L_3\cap L_1$. Then
\begin{equation}\label{eq:G1:4}
 (D-H)(V-U)\ne c(D-U)(V-H)\qquad(c\in C_d).
\end{equation}
\end{enumerate}
Then there is an MNQ of order $mq+t$.
\end{lemma}

The proof shows that a constant row in an admissible word is unique and has label $d<m$, so~\textup{(ii)} refers to a defined slope set $C_d$.

\begin{proof}
We first record the combinatorics of words. Any two rows of~\eqref{eq:G1:2} share exactly one position, and the six shared positions are distinct, so every position lies in exactly two rows. By idempotence and cancellation in $P_m$ and $P_{m+1}$, each row is either constant or has three distinct labels. If two rows of an admissible word were constant, they would have the same label, and each remaining row would contain that label twice, so the word would be constant. If a row has the label $m$ throughout, each other row contains $m$ and so is a product in $P_{m+1}$, and so is the constant row by idempotence. The labels at $x,y,z$ then associate in $P_{m+1}$, and the word is constant. Hence an admissible word has at most one constant row, and its label is less than $m$. In~\textup{(ii)} the abscissae $D,U,V,H$ are pairwise distinct, because each pair of them occurs in a common nonconstant row and $s$ is injective.

The quasigroup consists of the points $(s(d),u)$ with $d<m$ and $u\in F$, together with the points $(s(m),u)$ for $u$ in a fixed $t$-element subset of $F$. On each full column $d<m$ use $Q_d$, and on the truncated column use an MNQ of order $t$. Each nonvertical affine graph $u=\lambda X+\mu$ meets every column at most once, so its points carry labels; on these points use the label operation $P_m$ if the graph misses the truncated column and $P_{m+1}$ if it meets it. Two distinct points lie either on a unique column or on a unique graph, and we multiply them there; the diagonal is idempotent. For a fixed point $p$, the columns and graphs through $p$, with $p$ removed, partition the remaining points, and on each of these sets the left and right translations by $p$ are bijections fixing $p$. Hence the operation is Latin.

Suppose that three points associate. Since every product lies on the column or graph through its factors, the labels of the points at the six positions $x,y,z$, $a=x*y$, $b=y*z$, $w=a*z=x*b$ form a word in which each row is a product in $P_m$ or $P_{m+1}$; a vertical product gives a constant row. If the word is constant, the three points lie in one column, and the MNQ on that column forces them to be equal. Otherwise the word is admissible, and we derive a contradiction. If the six points lie on one affine graph, then, since that graph is closed under the operation and carries an MNQ, the three points are equal and the word is constant. We may therefore subtract from every ordinate a suitable affine function $\lambda X+\mu$, which maps columns and graphs to columns and graphs, and write $x',y',\ldots$ for the new ordinates.

Suppose no row is constant, and subtract the affine function through the points at $x,y,a$. Then $x'=y'=a'=0$. If $z'=0$, the rows $(y,z,b)$ and $(a,z,w)$ also lie on the zero graph, and we are in the case just excluded. Otherwise interpolation on the other three rows gives
\[
 b'=\frac{B-Y}{Z-Y}\,z',\qquad
 w'=\frac{W-A}{Z-A}\,z'=\frac{W-X}{B-X}\,b'.
\]
The denominators are nonzero because the labels in each row are distinct. Cancelling $z'$ and clearing denominators contradicts~\eqref{eq:G1:3}.

Suppose one row is constant, with label $d<m$, and subtract the affine function through row $L_1$. Write $0,j',o'$ for the new ordinates at the first input, the second input and the output of the constant row. These three points lie in the full column $d$ and their ordinates were translated by the same amount, so the product formula of $Q_d$ gives $o'=cj'$ for some $c\in C_d$; no translation invariance of $Q_d$ is needed. The positions $L_1\cap L_2$ and $L_3\cap L_1$ lie on $L_1$ and have ordinate $0$. Interpolation on $L_2$ and on $L_3$ gives two expressions for the ordinate at the position $L_2\cap L_3$,
\[
 \frac{V-U}{D-U}\,j'=\frac{V-H}{D-H}\,o'=\frac{V-H}{D-H}\,cj'.
\]
By~\eqref{eq:G1:4} this forces $j'=0$, hence $o'=0$. Then $L_2$ and $L_3$ each have two zeros at distinct abscissae, so all rows lie on the graph of $L_1$, which we have excluded.
\end{proof}

For a common slope set the tests can be met by counting degrees.

\begin{lemma}\label{res:G1:2}
In Lemma~\ref{th:14} suppose that $C_d=C$ for all $d<m$. Let $\mathcal D$ be the set of admissible words with no constant row and $\mathcal H$ the set of distinct ordered quadruples $(d,u,v,h)$ of labels at which~\eqref{eq:G1:4} is tested, and write $n_j(\omega)$ for the multiplicity of the label $j$ in the word $\omega$. If
\begin{equation}\label{eq:G1:7}
 q>\max_{0\le j\le m}\Bigl(m+\sum_{\omega\in\mathcal D}n_j(\omega)+|C|\sum_{\varpi\in\mathcal H}\mathbf 1_{j\in\varpi}\Bigr),
\end{equation}
then some injection $s$ satisfies both tests.
\end{lemma}

\begin{proof}
Regard $s_0,\ldots,s_m$ as indeterminates. Each polynomial $(D-H)(V-U)-c(D-U)(V-H)$ is nonzero: for $c\ne0$ the specialization $H=D$ gives $-c(D-U)(V-D)$, and for $c=0$ the first product is nonzero. For~\eqref{eq:G1:3}, a label can repeat only at the pairs of positions $(x,z)$, $(y,w)$, $(a,b)$, which share no row. If some label occurs only once, its factors in the two products of~\eqref{eq:G1:3} pair it with two different labels: the partners of $x,y,z,a,b,w$ are $(b,w)$, $(z,b)$, $(y,a)$, $(w,z)$, $(x,y)$, $(a,x)$, respectively, each in a nonconstant row. The two products then have different irreducible linear factors involving that variable and are unequal by unique factorization. Otherwise the labels agree on all three pairs, and the two products are negatives of one another and nonzero, so their difference is nonzero because the characteristic is odd.

The product of all test polynomials and all $s_i-s_j$ with $i<j$ is a nonzero polynomial whose degree in $s_j$ is at most the expression in~\eqref{eq:G1:7}, since each position occurs once in each product of~\eqref{eq:G1:3} and each polynomial in~\eqref{eq:G1:4} is linear in each variable. A nonzero polynomial whose degree in each variable is less than $q$ does not vanish on all of $F^{m+1}$, by induction on the number of variables, and any nonvanishing point gives the required injection.
\end{proof}

The next lemma makes the interpolation effective at moderate orders.

\begin{lemma}\label{res:G1:3}
For each pair $(m,q)$ below there are $P_m$, $P_{m+1}$, MNQs $Q_d$ on a field of order $q$ and an injection $s$ satisfying the hypotheses of Lemma~\ref{th:14} for every $1\le t\le q$ for which an MNQ of order $t$ exists:
\begin{center}
\begin{tabular}{ll}
\hline
$m$ & $q$\\
\hline
$16$ & every prime $89\le q\le263$\\
$19$ & every prime $q\ge101$, and $q=121$\\
$20$ & $137$ and $233$\\
$23$ & $181$\\
\hline
\end{tabular}
\end{center}
\end{lemma}

\begin{proof}
The tables $P_m,P_{m+1}$ are given in \program{G1/interpolation.py}; several of them come from the constructions in~\cite[\S5]{DW}, and all are checked to be MNQs on every ordered triple. For $m=19$ the sets of the tests have $|\mathcal D|=4308$ and $|\mathcal H|=200$, and the right side of~\eqref{eq:G1:7} with $|C|=2$ equals $1503$; for $m=16,20,23$ the corresponding triples are $(2390,165,1043)$, $(4622,181,1538)$ and $(6235,260,1800)$. For $m=19$ and primes $q>1503$, Theorem~\ref{thm:DWfield} applies to $F=\F_q$ and gives one MNQ $Q_{a,b}$ with $C=\{a,b\}$, and Lemma~\ref{res:G1:2} gives the injection.

For each remaining pair with $q$ prime, the program chooses slopes $a,b\notin\{0,1\}$ such that $ab$ and $(a-1)(b-1)$ are nonzero squares and $Q_{a,b}$ is an MNQ, and then an injection $s$ satisfying~\eqref{eq:G1:3} and~\eqref{eq:G1:4} with $C=\{a,b\}$, checking every condition exactly. The MNQ test rests on the following reduction. Multiplication by $a$ and by $b$ either preserves both classes of nonzero squares and nonsquares or exchanges them, according as $a$ is a square, so $\theta$ in~\eqref{eq:Qab} is a permutation; the same holds for $\theta-\id$ with the multipliers $a-1,b-1$. Hence $Q_{a,b}$ is Latin. It is idempotent and invariant under all translations and under multiplication by nonzero squares. An associative triple with $x=y$ gives $x*(x*z)=x*z$, so $x*z=z=z*z$ by left cancellation, and $x=z$ by right cancellation. Any other triple can be normalized to $x=0$ with $y$ equal to $1$ or to a fixed nonsquare, and for these two values of $y$ the program checks
\[
 \theta(y)+\theta\bigl(z-\theta(y)\bigr)\ne\theta\bigl(y+\theta(z-y)\bigr)\qquad(z\in\F_q).
\]
For $q=121$ the field is $\F_{11}[I]/(I^2+1)$, and the program checks the operation $Q_{a,b}$ it uses on all ordered triples.
\end{proof}

\begin{theorem}\label{res:G1:4}
Every integer $n>1934$ is the order of an MNQ. So is every balanced integer $n>1922$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:DW} it suffices to treat orders $n=2p$ and balanced orders $n$; all of them are $\equiv2\pmod4$. Let $q\ge401$ be prime. For every even $n$ with $19q+79\le n\le20q$, the integer $t=n-19q$ is odd with $79\le t\le q$, so an MNQ of order $t$ exists, and Lemmas~\ref{res:G1:3} and~\ref{th:14} with $m=19$ give an MNQ of order $n$. These intervals cover every even $n\ge19\cdot401+79=7698$. Indeed, \program{G1/interpolation.py} checks that $19q'+79\le20q$ for all consecutive primes $401\le q<q'\le60000$, and the largest prime below $60000$ exceeds $58837$. For $n\ge20\cdot58837$ put $x=n/20$. By Axler~\cite[Theorem~1.5]{Ax}, for every real $x\ge58837$ there is a prime $q$ with $x<q\le x(1+1.1817/\log^3x)$. Since $\log x>10$ we have $q<1.01x$, so $19q+79<19.19x+79<20x=n<20q$.

For the orders below $7698$, let $K$ consist of $1$ and the integers $t\ge9$ that Theorem~\ref{thm:DW} provides, and let
\[
 E=\bigl\{mq+t:\ (m,q)\text{ as in Lemma~\ref{res:G1:3}},\ q\le401,\ t\in K,\ t\le q\bigr\}.
\]
Every element of $E$ is the order of an MNQ. An exact enumeration in the same program shows that $E$ contains every order $2p$ with $1934<2p<7698$ and every balanced order $n$ with $1922<n<7698$.
\end{proof}

The program \program{G3/register.py} checks that the orders $2p\le1934$ in $E$ are exactly
\begin{equation}\label{list:G1}
 1478,\quad1502,\quad1726,\quad1766,\quad1814,\quad1822,
\end{equation}
and that the balanced orders $n\le1922$ in $E$ are $1702$, $1798$ and $1886$.

\subsection{Joins at one point}\label{aux:G2}

Several copies of one MNQ can be glued at a single common point. The products between different copies are prescribed through coordinates, and associativity at the common point becomes a condition on three sets of differences.

Let $Q$ be an MNQ of order $q+1$, written by juxtaposition, with a distinguished point $\infty$, and put $Q^\circ=Q\setminus\{\infty\}$. For $u\in Q^\circ$ define $L(u)$, $R(u)$ and $T(u)$ by
\[
 L(u)=\infty u,\qquad R(u)=u\infty,\qquad u\,T(u)=\infty.
\]
These are permutations of $Q^\circ$, because the translations by $\infty$ fix $\infty$, and the cells containing the symbol $\infty$ form a permutation that fixes $\infty$. For a bijection $A\colon Q^\circ\to\Z/q$ put
\[
 D_L(A)=\{A(Lu)-A(u)\},\qquad D_R(A)=\{A(Ru)-A(u)\},\qquad S(A)=\{A(u)+A(Tu)\},
\]
where $u$ runs over $Q^\circ$. Only the additive group of $\Z/q$ is used, so $q$ need not be prime.

\begin{lemma}\label{res:G2:2}
Let $(I,\circ)$ be a finite idempotent Latin square. Take a copy of $Q$ for each label $i\in I$, identify their points $\infty$, and write the other points as $(i,u)$ with $u\in Q^\circ$. Within each copy use $Q$. For each ordered pair of labels $i\ne j$ choose bijections $A,B,C\colon Q^\circ\to\Z/q$ and $c\in\Z/q$, possibly depending on the pair, and put
\[
 (i,u)*(j,v)=\bigl(i\circ j,\;C^{-1}(A(u)+B(v)+c)\bigr).
\]
This is an idempotent Latin operation of order $|I|q+1$. If for each pair
\begin{equation}\label{eq:G2:10}
 D_L(A)\cap D_L(C)=D_R(B)\cap D_R(C)=D_R(A)\cap D_L(B)=\varnothing,
\end{equation}
then no nonconstant triple containing $\infty$ is associative.
\end{lemma}

\begin{proof}
A translation by $\infty$ permutes each copy. A translation by $(i,u)$ permutes the copy of $i$, and on another punctured copy $j$ it maps onto the punctured copy $i\circ j$ or $j\circ i$; these output labels run through the corresponding translation of $I$, and the coordinates are bijective by construction. Idempotence holds in each copy. A triple inside one copy is settled by $Q$; this includes every triple in which $\infty$ occurs at least twice. Any other triple containing $\infty$ has two finite entries $(i,u)$ and $(j,v)$ with $i\ne j$. Put $w=C^{-1}(A(u)+B(v)+c)$. Associativity of $(\infty,(i,u),(j,v))$ would give $A(Lu)-A(u)=C(Lw)-C(w)$; associativity of $((i,u),(j,v),\infty)$ would give $B(Rv)-B(v)=C(Rw)-C(w)$; and associativity of $((i,u),\infty,(j,v))$ would give $A(Ru)-A(u)=B(Lv)-B(v)$. All three are excluded by~\eqref{eq:G2:10}.
\end{proof}

\begin{lemma}\label{res:G2:3}
In Lemma~\ref{res:G2:2} assume~\eqref{eq:G2:10}, assume that $I$ is an MNQ, and assume that for all $i\ne j$
\begin{equation}\label{eq:G2:11}
 i\circ(i\circ j)\ne j,\qquad(j\circ i)\circ i\ne j,\qquad j\circ(i\circ j)\ne i.
\end{equation}
Then the operation is an MNQ.
\end{lemma}

\begin{proof}
It remains to consider three finite inputs not all in one copy. If both intermediate products and the common final product are finite, projection to the labels gives a nonconstant associative triple in $I$, which is impossible. If the first intermediate product is $\infty$, the labels are $i,i,j$ with $i\ne j$, and the two final labels are $j$ and $i\circ(i\circ j)$; the second product is between different copies because $i\circ j\ne i$, so the first inequality of~\eqref{eq:G2:11} applies. A second intermediate product equal to $\infty$ leads in the same way to the second inequality. Finally, if both intermediate products are finite and both final products equal $\infty$, the labels $i,j,k$ of the inputs satisfy $i\circ j=k$ and $j\circ k=i$. Here $i=j$ would make all labels equal, and otherwise the third inequality of~\eqref{eq:G2:11} applies.
\end{proof}

For three or five copies the label MNQ can be replaced by the midpoint operation $i\circ j=(i+j)/2$ on $\Z/m$, which is idempotent and Latin for odd $m$ but not an MNQ.

\begin{lemma}\label{res:G2:4}
Suppose $q>4$ and $m\in\{3,5\}$. Give each label $i\in\Z/m$ a bijection $A_i\colon Q^\circ\to\Z/q$, and suppose that the sets
\[
 E_i=D_L(A_i)\cup D_R(A_i)\cup\begin{cases}S(A_i),&m=3,\\\varnothing,&m=5,\end{cases}
\]
are pairwise disjoint. Then there is an MNQ of order $mq+1$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{res:G2:2} with the midpoint operation on $\Z/m$, in the coordinates $A_i$ on the copy of $i$: for $i\ne j$ and $k=i\circ j$ the cross product sends coordinates $x,y$ to $x+y+c_{ij}$ in copy $k$, so $A=A_i$, $B=A_j$, $C=A_k$. For $m=5$ take $c_{ij}=i$, using the representatives $0,\ldots,4$. For $m=3$ take $c_{ij}=1$ if $j-i\equiv1\pmod3$ and $c_{ij}=-1$ otherwise. Since $i,j,k$ are distinct, \eqref{eq:G2:10} follows from the disjointness of $E_i,E_j,E_k$.

Consider finite inputs with labels $i,j,h$, not all equal. Suppose first that both intermediate products and the common final product are finite. Associativity of the projected midpoints gives $(i+j+2h)/4=(2i+j+h)/4$, so $h=i$; then $i\ne j$, and all four products are cross products. Comparing the coordinates, the constants would satisfy $c_{ij}+c_{ki}=c_{ji}+c_{ik}$ with $k=i\circ j$. For five labels this gives $k=j$ because $q>4$, and for three labels the two sides differ by $\pm4\not\equiv0\pmod q$; both are impossible.

If an intermediate product is $\infty$, or both final products are $\infty$, the argument of Lemma~\ref{res:G2:3} shows that one of the equalities excluded in~\eqref{eq:G2:11} holds for the midpoint operation. For five labels each of these equalities implies $3(i-j)=0$, which is impossible. For three labels there are three further cases, in which we write $x,y,z$ for the input coordinates. If the labels are $i,i,j$ and the first intermediate product is $\infty$, then $x+y\in S(A_i)$. With $k=i\circ j$ the right side has coordinate $x+y+z+c_{ij}+c_{ik}=x+y+z$, while the left side is $L$ applied to the third input in copy $j$, so $x+y\in D_L(A_j)$, contradicting disjointness. If the labels are $j,i,i$ and the second intermediate product is $\infty$, then $y+z\in S(A_i)$ and $c_{ji}+c_{ki}=0$ for $k=j\circ i$, and equality would give $y+z\in D_R(A_j)$. If both final products are $\infty$ and the intermediate products are finite, the labels $i,j,k$ are distinct with $k=i\circ j$ and $i=j\circ k$. Then $x+y+c_{ij}+z\in S(A_k)$ and $x+y+z+c_{jk}\in S(A_i)$, and since $c_{ij}=c_{jk}$ this contradicts disjointness.
\end{proof}

\subsection{Twisted products}\label{aux:G3}

An MNQ can be spread over the fibers of an idempotent Latin square of labels, with cross products given by addition twisted by offsets. This proves Theorem~\ref{h:product}, which gives MNQs of order $mn$ from one of order $n>1$ for every $m\ge3$, without the condition $m\le n$ of Theorem~\ref{thm:DWproduct}.

\begin{lemma}\label{res:G3:1}\label{res:G4:1}
Let $(I,\circ)$ be a finite idempotent Latin square and $Q$ an MNQ of order $n$, identified with $\Z/n$ as a set by any bijection. Suppose that for distinct $i,j\in I$ there are offsets $c(i,j)\in\Z/n$ such that, whenever $x,y,z\in I$ are not all equal and
\[
 a=x\circ y,\qquad b=y\circ z,\qquad w=a\circ z=x\circ b,
\]
we have
\begin{equation}\label{eq:G3:3}
 c(x,y)+c(a,z)\ne c(y,z)+c(x,b).
\end{equation}
Use $Q$ on each fiber $\{i\}\times\Z/n$, and for $i\ne j$ put
\[
 (i,u)*(j,v)\coloneqq\bigl(i\circ j,\;u+v+c(i,j)\bigr).
\]
This is an MNQ of order $n|I|$.
\end{lemma}

\begin{proof}
Each of the four products in~\eqref{eq:G3:3} has distinct inputs, so the offsets are defined. Indeed, if $x=y$ then $b=x\circ b$, so $b=x$ and $z=x$; if $y=z$ then $a\circ y=a$, so $a=y$ and $x=y$; if $a=z$ then $x\circ b=a=x\circ y$, so $b=y$ and $z=y$; and if $x=b$ then $a\circ z=x=y\circ z$, so $a=y$ and $x=y$. These deductions use only idempotence and cancellation.

Idempotence holds in each fiber. A left or right translation permutes the fibers through the corresponding translation of $I$, and within each fiber it is a translation of $Q$ or an addition of a fixed residue, so the operation is Latin. An associative triple projects to an associative triple of labels. If all labels agree, the MNQ property of $Q$ applies. Otherwise all four products are between different fibers, both bracketings have second coordinate equal to the sum of the three input coordinates plus an offset sum, and~\eqref{eq:G3:3} says that the offset sums differ.
\end{proof}

\begin{lemma}\label{res:G3:2}
For odd $l\ge3$ there is $g\colon(\Z/l)\setminus\{0\}\to\{0,1\}$ such that $f(e)=g(e)-g(-e)$ satisfies $f(e)\ne f(e/2)$ for every $e\ne0$.
\end{lemma}

\begin{proof}
We construct an odd function $f$ with values in $\{-1,0,1\}$ by assigning the pairs $\{e,-e\}$ one at a time. For the representative $e$, choose $f(e)$ different from the values already assigned at $2e$ and $e/2$; this is at most two exclusions, and oddness gives the corresponding inequalities at $-e$. A neighbor $2e$ or $e/2$ lies in the current pair only if $3e=0$, and then both neighbors equal $-e$ and $f(e)=1$ works. Finally set $g(e)=1$ if $f(e)=1$ and $g(e)=0$ otherwise.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{h:product}]
Let $Q$ be an MNQ of order $n>1$. Then $n\ge9$, since there is no MNQ of order $2$ to $8$~\cite[\S1]{DW}. For odd $m$ use the labels $\Z/m$ with the midpoint operation $x\circ y=(x+y)/2$. Comparing $(x+y+2z)/4$ with $(2x+y+z)/4$ shows that every associative word of labels has $x=z$. For a nonconstant such word take the offsets $c(x,y)=g(y-x)$ of Lemma~\ref{res:G3:2} with $l=m$. With $e=y-x$, the left side minus the right side of~\eqref{eq:G3:3} is $f(e)-f(e/2)$, which is a nonzero integer of absolute value at most two, hence nonzero modulo $n$. Lemma~\ref{res:G3:1} gives the MNQ.

Now let $m$ be even, put $l=m-1\ge3$, $G=\Z/l$ and $\eta=1/2\in G$, and use the labels $G\cup\{\star\}$. Prolong the midpoint operation by
\[
 x\circ(x+1)=\star,\qquad x\circ\star=x+\eta,\qquad\star\circ y=y-\eta,\qquad\star\circ\star=\star\qquad(x,y\in G),
\]
leaving all other products of finite labels unchanged. In each finite row and column the displaced midpoint reappears in the new column or row, and the new translations permute the finite labels, so this is an idempotent Latin square. Choose $V\colon G\to\{0,1,2\}$ with $V(x)\ne V(x+\eta)$, and, when $3\nmid l$, also $U\colon G\to\{0,1,2\}$ with $U(x)\ne U(x+1/3)$. Both exist by coloring greedily, since each vertex has at most two neighbors at the indicated steps. Define integer offsets, reduced modulo $n$, by
\[
\begin{array}{c|cc}
 &3\mid l&3\nmid l\\\hline
 c(\star,y)&0&0\\
 c(x,\star)&1+V(x)&3+V(x)\\
 c(x,x+1)&3&U(x)\\
 c(x,y),\ y-x\notin\{0,1\}&g(y-x)&g(y-x)
\end{array}
\]
for finite $x,y$, where $g$ is given by Lemma~\ref{res:G3:2} on $G$.

We check~\eqref{eq:G3:3} for every nonconstant associative word. No label repeats within a row $(x,y,a)$, $(y,z,b)$, $(a,z,w)$, $(x,b,w)$, so $\star$ occurs at most twice, and twice only at $x,z$, at $y,w$ or at $a,b$. If $\star$ does not occur, all four products are midpoints with ordinary offsets, and the odd case applies.

Suppose $\star$ occurs once. If $x=\star$, the two final labels are $(y+z)/2-\eta/2$ and $(y+z)/2-\eta$; if $z=\star$ they are $(x+y)/2+\eta$ and $(x+y)/2+\eta/2$; if $y=\star$ they are $(x+z)/2+\eta/2$ and $(x+z)/2-\eta/2$. None of these words is associative. If only $w=\star$, put $e=y-x\ne0$. Then $z=a+1=x+e/2+1$ and $b=x+1=(y+z)/2$, so $3e=2$, which requires $3\nmid l$, and $z-y=e$. The ordinary offsets cancel and~\eqref{eq:G3:3} becomes $U(a)\ne U(x)$, which holds because $a=x+1/3$. If only $a=\star$, write $y=x+1$ and $z=y+\delta$ with $\delta\ne0$. Then $z-\eta=x+\eta+\delta$ must equal $(x+b)/2=x+\eta+\delta/4$, so $3\delta=0$ and $3\mid l$; the left side of~\eqref{eq:G3:3} is $3+0$ and the right side is at most $2$. If only $b=\star$, write $y=x+e$ with $e\ne0$ and $z=y+1$. Then $(a+z)/2=x+\eta+3e/4$ must equal $x+\eta$, so $3e=0$ and $3\mid l$; the left side is at most $2$ and the right side is $3+1+V(x)\ge4$.

Suppose $\star$ occurs twice. If $x=z=\star$, then $a=y-\eta$ and $b=y+\eta$, and the two offset sums are $c(y-\eta,\star)$ and $c(y,\star)$, which differ by the choice of $V$. If $a=b=\star$, then $y=x+1$ and $z=x+2$, and associativity would require $z-\eta=x+\eta$, which is impossible. If $y=w=\star$, then $a=x+\eta$, $z=a+1$ and $b=x+1$, and the left side minus the right side is $c(x,\star)+c(a,a+1)-c(x,x+1)$. For $3\mid l$ this lies in $[1,3]$, and for $3\nmid l$ it equals $3+V(x)+U(a)-U(x)\in[1,7]$.

In every case that requires a comparison, the two offset sums differ by a nonzero integer of absolute value at most $7$. Since $n\ge9$, they differ modulo $n$, and Lemma~\ref{res:G3:1} proves the theorem.
\end{proof}

\begin{corollary}\label{res:G3:4}
Every balanced integer $2pr$ with $r\ge13$ is the order of an MNQ.
\end{corollary}

\begin{proof}
An odd prime $r\ge13$ lies outside all exceptions of Theorem~\ref{thm:DW}, so an MNQ of order $r$ exists. Theorem~\ref{res:G3:3} with $n=r$ and $m=2p\ge6$ gives an MNQ of order $2pr$.
\end{proof}

\subsection{Hosts with a prescribed boundary}\label{aux:G4}

Lemma~\ref{res:G3:1} also produces hosts for the joins of Lemmas~\ref{res:G2:2}--\ref{res:G2:4} whose behavior at the distinguished point can be prescribed. Let $(I,\circ)$ be an idempotent Latin square on $\{0,\ldots,k-1\}$, let $Q$ be an MNQ on $\Z/b$, and let the offsets $c(i,j)$ satisfy~\eqref{eq:G3:3}, so that Lemma~\ref{res:G3:1} gives an MNQ of order $kb$. Puncture it at $\infty=(0,0)$. For $i\ne0$ let $j$ be the label with $i\circ j=0$; then $j\ne0$ and $j\ne i$ by idempotence and cancellation, and the maps $L$, $R$, $T$ of Section~\ref{aux:G2} are
\[
 L(i,v)=\bigl(0\circ i,\;v+c(0,i)\bigr),\qquad
 R(i,v)=\bigl(i\circ0,\;v+c(i,0)\bigr),\qquad
 T(i,v)=\bigl(j,\;-v-c(i,j)\bigr).
\]
Outside the fiber of $0$ these maps therefore depend only on the cells of $I$ in the row and the column of $0$ and the cells containing the symbol $0$, together with the offsets there. Choosing these cells and offsets makes the sets $D_L(A)$, $D_R(A)$ and $S(A)$ small for suitable coordinates $A$, which is what the disjointness conditions of Lemmas~\ref{res:G2:2} and~\ref{res:G2:4} require.

\subsection{An MNQ of order eighteen}\label{sec:order18}

The smallest balanced order is $18$, and an MNQ of this order serves as an ingredient in several later constructions. Write the elements of $\{0,\ldots,17\}$ as $9i+u$ with $i\in\{0,1\}$ and $u\in\Z/9$, and let $\tau_e(9i+u)=9i+(u+e)$ translate within each block of nine. Put
\begin{align*}
 R_0&=(0,2,4,9,3,14,1,10,16,15,17,12,5,8,13,7,6,11),\\
 R_1&=(13,7,12,8,15,3,11,14,2,9,6,16,0,17,5,4,1,10),
\end{align*}
indexed from $0$, and define
\begin{equation}\label{eq:order18}
 (9i+u)*y=\tau_u\bigl(R_i[\tau_{-u}(y)]\bigr).
\end{equation}
Each $\tau_e$ is an automorphism of this operation, so the table is determined by its rows $0$ and $9$, which are $R_0$ and $R_1$.

\begin{lemma}\label{lem:order18}
The operation~\eqref{eq:order18} is an MNQ of order $18$.
\end{lemma}

\begin{proof}
The program \program{B2/order18.py} builds the table from $R_0,R_1$ and checks idempotence, the Latin property and the MNQ condition on all $18^3$ ordered triples.
\end{proof}

\section{Further constructions}\label{sec:G}

This section gives four further constructions of maximally nonassociative quasigroups, used at orders that the constructions of the previous section do not reach: three long blocks with a short block, disjoint transversals in a product table, regular group actions with a tail, and a prolongation of five blocks. Each is followed by the finite certificate for the orders at which it is used.

\subsection{Four blocks with a short block}\label{aux:G5}

Three blocks of size $q$ and one block of size $t\le q$ give an MNQ of order $3q+t$ at the orders
\[
 70=3\cdot18+16,\qquad 98=3\cdot27+17,\qquad 242=3\cdot61+59,
\]
and, by a special choice of the data, at five further orders. The short block is a subquasigroup, not a point common to several copies. A product of elements from two different long blocks lands in the third long block or in the short block, according to the difference of the coordinates.

\begin{lemma}\label{res:G5:1}
Let $G$ be a finite additive abelian group of order $q$, and let $J$ be a set of size $t$ with $1\le t\le q$. On the disjoint union of $J$ and three copies of $G$ indexed by $i\in\Z/3$, write $x_i$ for the element $x$ of copy $i$. For each $i$ fix $r_i,c_i\in G$ and injections $\iota_i,B_i\colon J\to G$, put $\Delta_i=G\setminus \iota_i(J)$, and let $P_i\colon\Delta_i\to G$ be a map such that
\[
 h\mapsto P_i(h)\qquad\text{and}\qquad h\mapsto P_i(h)-h
\]
are bijections from $\Delta_i$ onto $G\setminus B_i(J)$ and onto $G\setminus(-B_i(J))$, respectively. Take arbitrary idempotent Latin operations within each of the four blocks, and for $a\in J$ and $x,y\in G$ put
\[
\begin{aligned}
 x_i*a&=(x+B_i(a)+r_i)_{i-1},\\
 a*y_{i+1}&=(y-B_i(a)+r_i)_{i-1},\\
 x_i*y_{i-1}&=(-x-y+c_i)_{i+1},\\
 x_i*y_{i+1}&=\begin{cases}
 a&\text{if } y-x=\iota_i(a),\\
 (x+P_i(y-x)+r_i)_{i-1}&\text{if } y-x\in \Delta_i.
 \end{cases}
\end{aligned}
\]
Then the resulting operation is idempotent and Latin.
\end{lemma}

\begin{proof}
Idempotence holds within the four blocks. In row $x_i$, the columns of block $i$ give block $i$ bijectively and the columns of block $i-1$ give block $i+1$ bijectively. As $y$ ranges over block $i+1$, the difference $y-x$ ranges once over $G$. The differences in $\iota_i(J)$ give each element of $J$ once, and the others give, by the first bijection, exactly the complement in block $i-1$ of the outputs of $x_i*J$, without repetition. In column $y_{i+1}$ the rows of block $i+1$ give that block, and the rows of block $i-1$ give block $i$ by the third rule. The rows of block $i$ give $J$ once and, for $h=y-x\in\Delta_i$, the elements of block $i-1$ with coordinate $y+P_i(h)-h+r_i$; by the second bijection these complement the outputs of $J*y_{i+1}$. Finally, a row or column indexed by $J$ permutes the three long blocks by translations of the coordinates and contains a row or column of the operation on $J$. Hence every row and every column is a permutation.
\end{proof}

\begin{lemma}\label{res:G5:2}
For $n=70,98,242$ and the data below, the operation of Lemma~\ref{res:G5:1} is an MNQ of order $n$.
\end{lemma}

\begin{proof}
At $70$ we take $G=\Z/18$ and $t=16$, with $\iota_i(J)=G\setminus\{0,12\}$, $B_i(J)=G\setminus\{0,6\}$, $P_i(0)=0$ and $P_i(12)=6$, so that $P_i(h)-h$ takes the values $0,12$. The long blocks carry relabelings of the MNQ of order $18$ of Lemma~\ref{lem:order18}, and the short block carries an MNQ of order $16$ of the form $a+\pi(a'-a)$ on $\Z/8\times\Z/2$, for a permutation $\pi$ fixing $0$. At $98$ we take $G=(\Z/3)^3$, $t=17$, $B_i=-\iota_i$ and $P_i(h)=-h$, so that $P_i(h)-h=h$; the long blocks carry an operation $x+\pi(y-x)$ on $G$ for a permutation $\pi$ of $G$ fixing $0$, and the short block a quadratic operation $u+\theta(v-u)$ on $\Z/17$, in which $\theta$ multiplies square differences by one slope and the other differences by another. At $242$ we take $G=\Z/61$, $t=59$, $\iota_i(J)=G\setminus\{0,1\}$ and $B_i(J)=31\,\iota_i(J)=G\setminus\{0,31\}$, where $31=2^{-1}$ in $\Z/61$, with $P_i(0)=0$ and $P_i(1)=31$, so that $P_i(1)-1=-31$; all four blocks carry quadratic operations on $\Z/61$ or $\Z/59$. In each case the maps $P_i$ satisfy the hypotheses of Lemma~\ref{res:G5:1}. The remaining data, namely the injections $\iota_i,B_i$, the shifts $r_i,c_i$ and the four block operations, are listed in \program{G5/short_block.py}. This program builds the three tables, checks that each is idempotent and Latin, and compares both bracketings on all $n^3$ ordered triples; equality holds exactly on the $n$ constant triples.
\end{proof}

The special case $P_i(h)=h/2$ of Lemma~\ref{res:G5:1}, with the same set of differences $\Delta_i$ for all three long blocks, gives five more orders.

\begin{lemma}\label{res:G7:2}
MNQs of orders $74$, $86$, $94$, $106$ and $122$ exist.
\end{lemma}

\begin{proof}
For these orders $n=3q+t$ with
\[
 (q,t)=(19,17),\ (23,17),\ (25,19),\ (27,25),\ (31,29).
\]
Let $G$ be $\Z/q$ for prime $q$, $(\Z/5)^2$ for $q=25$ and $(\Z/3)^3$ for $q=27$, and code the elements of $G$ by the integers $0,\dots,q-1$, using base-$5$ and base-$3$ digits in the last two cases. Since $q$ is odd, halving is a bijection of $G$. Let $\Delta$ be the set of elements with codes $0,\dots,q-t-1$, and take $\Delta_i=\Delta$ for each $i$. Let $B_i=B$ be the enumeration of $\{b\in G:2b\notin\Delta\}$ in increasing order of codes, and let each $\iota_i$ be a bijection from $J$ onto $G\setminus\Delta$. The map $P_i(h)=h/2$ sends $\Delta$ onto $\tfrac12\Delta=G\setminus B(J)$, and $P_i(h)-h=-h/2$ sends it onto $-\tfrac12\Delta=G\setminus(-B(J))$, so Lemma~\ref{res:G5:1} applies, with cross products
\[
 x_i*y_{i+1}=\bigl(x+\tfrac12(y-x)+r_i\bigr)_{i-1}\qquad (y-x\in\Delta).
\]
Each block carries an operation $x+f(y-x)$ for a permutation $f$ fixing $0$ of its group, which is $G$ for the long blocks and, for the short block of size $t$, the group $\Z/t$ for prime $t$ and $(\Z/5)^2$ for $t=25$. The shifts $r_i,c_i$, the bijections $\iota_i$ and the four permutations $f$ are listed in \program{G7/joint_verifier.py}. This program builds the five tables, checks that each is idempotent and Latin, and compares both bracketings on all $n^3$ ordered triples; equality holds exactly on the $n$ constant triples.
\end{proof}

\subsection{Disjoint transversals}\label{aux:G6}

A second way to attach a tail of $t\le q$ new elements to $m$ blocks of size $q$ replaces the entries of a product table along $t$ disjoint transversals. The label operation need only be idempotent and Latin of order $m$, so no MNQ of order $m$ or $m+1$ is required, and a single transversal of labels accounts for all $t$ new elements, even when $t$ exceeds $q/2$. The construction gives the $36$ orders of~\eqref{list:G6}.

\begin{lemma}\label{res:G6:1}
Let $I$ be a set of $m$ labels and $P$ an idempotent Latin operation on $I$. Let $A$ be a fixed-point-free permutation of $I$ such that $B(i)=P(i,A(i))$ is a permutation, and put $C=BA^{-1}$. Let $G$ be a finite additive abelian group of order $q$, and let $R$ be an automorphism of $G$ such that $1+R$ is also an automorphism, where $1$ denotes the identity map. Take idempotent Latin operations $H$ on $G$ and $K$ on a set $J$ disjoint from $I\times G$, of size $1\le t\le q$. Let $\iota_i\colon J\to G$ be injections, and let $e_{ij}\in G$ for $i\ne j$ be offsets with $e_{i,A(i)}=0$. On each block $\{i\}\times G$ use $H$ in the second coordinate, and on $J$ use $K$. For $i\ne j$ put
\[
(i,x)*(j,y)=
\begin{cases}
a & \text{if } j=A(i)\text{ and } y=Rx+\iota_i(a)\text{ with } a\in J,\\
(P(i,j),x+y+e_{ij}) &\text{otherwise},
\end{cases}
\]
and for $a\in J$ put
\[
\begin{aligned}
(i,x)*a&=(B(i),U_i(x,a)), & U_i(x,a)&=x+Rx+\iota_i(a),\\
a*(j,y)&=(C(j),V_j(a,y)), & V_j(a,y)&=y+R^{-1}\bigl(y-\iota_{A^{-1}(j)}(a)\bigr).
\end{aligned}
\]
This is an idempotent Latin operation of order $mq+t$ on $(I\times G)\sqcup J$.
\end{lemma}

\begin{proof}
Fill all off-diagonal blocks by the second rule first. The result is Latin: for a fixed first input the output labels run through a row of $P$, and within each block the outputs are a translate of $G$ or a row of $H$; columns are handled in the same way with columns of $P$ and $H$. For each $a\in J$, the cells $\bigl((i,x),(A(i),Rx+\iota_i(a))\bigr)$ meet each row and each column once, since $A$ and $R$ are permutations. They contain every old symbol once, because their entries are $(B(i),(1+R)x+\iota_i(a))$. These transversals are pairwise disjoint by injectivity of $\iota_i$. Replace their entries by $a$, and move each displaced symbol to column $a$ of its row and to row $a$ of its column. The row transfer gives $U$, and solving $y=Rx+\iota_i(a)$ for $x$ gives $V$. Every old row and column now contains every symbol once. Each new row and column contains every old symbol once and receives every new symbol once from $K$. No old diagonal cell was changed, and $K$ is idempotent.
\end{proof}

The associative triples of this operation are controlled by their labels. Represent the tail by a single new label $\star$, and define sets of possible labels by
\[
F(i,j)=\{P(i,j)\}\cup\{\star:j=A(i)\},\quad
F(i,\star)=\{B(i)\},\quad F(\star,j)=\{C(j)\},\quad F(\star,\star)=\{\star\}
\]
for $i,j\in I$. A \emph{projected word} is a sextuple $(i,j,k,p,v,w)$ of labels with $i,j,k$ not all equal and
\[
 p\in F(i,j),\qquad v\in F(j,k),\qquad w\in F(p,k)\cap F(i,v).
\]

\begin{lemma}\label{res:G6:2}
Under the hypotheses of Lemma~\ref{res:G6:1}, suppose that $H$ and $K$ are MNQs and that the following conditions hold.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Every projected word not containing $\star$ has all four pairs $(i,j)$, $(p,k)$, $(j,k)$, $(i,v)$ off the diagonal and satisfies
\[
 e_{ij}+e_{pk}\ne e_{jk}+e_{is}.
\]
\item Every projected word containing $\star$ has one of the forms
\[
\begin{aligned}
 &(\star,j,\star,C(j),B(j),w)\quad\text{with } w=B(C(j))=C(B(j)),\\
 &(i,A(i),A(i),\star,A(i),B(i)),\\
 &(i,i,A(i),i,\star,B(i)),
\end{aligned}
\]
where $i,j\in I$.
\item For all distinct $x,y\in G$,
\[
 H(x,y)\ne x-R(y-x),\qquad H(x,y)\ne y+R^{-1}(y-x).
\]
\item For each $j\in I$ with $B(C(j))=C(B(j))$ and all $a,b\in J$,
\[
 U_{C(j)}(V_j(a,0),b)\ne V_{B(j)}(a,U_j(0,b)).
\]
\end{enumerate}
Then the operation of Lemma~\ref{res:G6:1} is an MNQ.
\end{lemma}

\begin{proof}
A triple whose three inputs carry the same label lies in a subquasigroup, a block or $J$, so $H$ and $K$ settle it. Every other associative triple gives a projected word. If the word avoids $\star$, both final coordinates are the sum of the three input coordinates plus one of the two offset sums in condition~(1), so they differ.

In the first form of condition~(2), write the inputs as $a,(j,y),b$. The two final coordinates are $U_{C(j)}(V_j(a,y),b)$ and $V_{B(j)}(a,U_j(y,b))$. Their linear parts in $y$ are $(1+R)(1+R^{-1})$ and $(1+R^{-1})(1+R)$, which coincide because both equal $2+R+R^{-1}$. Hence it suffices that they differ at $y=0$, which is condition~(4).

In the second form, let the three input coordinates be $x,y,z$ and write $a$ for the first intermediate product, so that $y=Rx+\iota_i(a)$. The left bracketing has coordinate
\[
 z+R^{-1}\bigl(z-\iota_i(a)\bigr)=x+z+R^{-1}(z-y),
\]
whereas the right bracketing is a finite product with coordinate $x+H(y,z)$, since $e_{i,A(i)}=0$. When $y\ne z$, condition~(3) excludes equality. When $y=z$, the inner product on the right would repeat the product that gives $a$, contradicting its finite label.

In the third form, the second intermediate product is $a$, with $z=Ry+\iota_i(a)$. The left bracketing is finite with coordinate $H(x,y)+z$, and the right bracketing has coordinate $x+Rx+\iota_i(a)=x-R(y-x)+z$. Condition~(3) applies when $x\ne y$. When $x=y$, the inner product on the left would repeat the product that gives $a$, again a contradiction. These forms exhaust the projected words, and the constant triples associate by idempotence.
\end{proof}

\begin{lemma}\label{res:G6:3}
Each of the $36$ orders
\begin{equation}\label{list:G6}
\begin{gathered}
82,118,134,142,146,158,166,178,194,206,218,254,262,278,302,314,326,386,\\
394,398,422,446,458,482,542,554,614,662,674,734,758,794,842,878,914,974
\end{gathered}
\end{equation}
is of the form $mq+t$ for data satisfying the hypotheses of Lemmas~\ref{res:G6:1} and~\ref{res:G6:2}. In particular, there is an MNQ of each of these orders.
\end{lemma}

\begin{proof}
Each order is written as $n=mq+t$ with $m\in\{7,9,11\}$ and $1\le t\le q$. Except at $158=7\cdot20+18$, the group $G$ is the additive group of the field $\F_q$, the operation $H$ is $x+c(y-x)$ with one slope $c$ for square differences and another for the other differences, $R$ is multiplication by a field element $r$, and $\iota_i(a)=\lambda_i s_a+h$ for field elements $\lambda_i,h$ and distinct nonzero elements $s_a$. At $158$ the group is $G=\Z/10\times\Z/2$, the operation $H$ is $x+\pi(y-x)$ for a permutation $\pi$ of $G$ fixing $0$, and the tail is the MNQ of order $18$ of Lemma~\ref{lem:order18}. The labels, the permutation $A$, the offsets $e_{ij}$, the tails $K$ and the remaining parameters are listed in \program{G6/transversals.py}. This program checks that $A$, $B$, $R$ and $1+R$ are permutations, that $R$ is a homomorphism and the $\iota_i$ are injections, that $H$ and $K$ are MNQs, and conditions~(1)--(4) of Lemma~\ref{res:G6:2}. It also builds the $36$ tables of Lemma~\ref{res:G6:1}, checks that each is idempotent and Latin, and compares both bracketings on all $n^3$ ordered triples; equality holds exactly on the $n$ constant triples, which number $15\,404$ among the $6\,203\,688\,944$ ordered triples of the $36$ tables. The program \program{G6/check_tables.c} repeats the full check on the $36$ tables.
\end{proof}

\subsection{Regular actions with a tail}\label{aux:G8}

In the constructions of this subsection a group $G$ acts regularly by left multiplication on all but a few points, which form a tail fixed by the action. Associativity then needs to be tested only on triples whose first group element is the identity.

\begin{lemma}\label{res:G8:1}
Let $G$ be a finite group with identity $1_G$, and let $J$ be a nonempty finite set disjoint from $G$, with an idempotent Latin operation $K$. Choose distinct $d_a\in G\setminus\{1_G\}$ for $a\in J$, and put $\mathcal Y=\{d_a:a\in J\}$. Choose $b_a,c_a\in G$ for $a\in J$, and a map $f\colon G\setminus \mathcal Y\to G$ with $f(1_G)=1_G$. Put $F(d_a)=a$ and $F(u)=f(u)$ for $u\notin \mathcal Y$. Let $\lambda_g$ act on $G$ by left multiplication by $g$ and fix $J$ pointwise. Set
\begin{equation}\label{eq:G8:2}
x*y=\lambda_x F(x^{-1}y),\qquad x*a=xb_a,\qquad a*x=xc_a,\qquad a*a'=K(a,a')
\end{equation}
for $x,y\in G$ and $a,a'\in J$. This operation is idempotent, and it is Latin exactly when each of the two lists
\begin{equation}\label{eq:G8:3}
\bigl(f(u):u\notin \mathcal Y\bigr)\ \Vert\ (b_a:a\in J),\qquad
\bigl(u^{-1}f(u):u\notin \mathcal Y\bigr)\ \Vert\ (c_a:a\in J)
\end{equation}
contains every element of $G$ once, where $u$ ranges over $G$ and $\Vert$ denotes concatenation.

Assume~\eqref{eq:G8:3}. Then the operation is an MNQ exactly when $K$ is an MNQ and the two entries in each row of the following table are unequal for all $u,v\in G$ and $a,a'\in J$, except for $(u,v)=(1_G,1_G)$ in the first row. Each product $*$ in the table is a single application of~\eqref{eq:G8:2}.
\begin{center}
\begin{tabular}{lll}\hline
Input triple & Left bracketing & Right bracketing \\\hline
$(1_G,u,uv)$ & $F(u)*(uv)$ & $F(uF(v))$ if $v\notin \mathcal Y$, otherwise $b_{F(v)}$ \\
$(1_G,u,a)$ & $F(u)*a$ & $F(ub_a)$ \\
$(1_G,a,u)$ & $\lambda_{b_a} F(b_a^{-1}u)$ & $F(uc_a)$ \\
$(a,1_G,u)$ & $\lambda_{c_a} F(c_a^{-1}u)$ & $a*F(u)$ \\
$(1_G,a,a')$ & $b_a b_{a'}$ & $b_{K(a,a')}$ \\
$(a,1_G,a')$ & $c_a b_{a'}$ & $b_{a'} c_a$ \\
$(a,a',1_G)$ & $c_{K(a,a')}$ & $c_{a'}c_a$ \\\hline
\end{tabular}
\end{center}
\end{lemma}

\begin{proof}
In row $x\in G$, the columns in $G$ give every element of $J$ once together with the elements $xf(u)$, and the columns in $J$ give the elements $xb_a$. In column $y\in G$, write the row index as $yu^{-1}$; the outputs in $G$ from rows in $G$ are $yu^{-1}f(u)$, and the rows in $J$ give $yc_a$. Thus these rows and columns are permutations exactly under~\eqref{eq:G8:3}. A row or column indexed by $J$ acts on $G$ by a right multiplication and on $J$ by a row or column of $K$. The diagonal is fixed because $f(1_G)=1_G$ and $K$ is idempotent.

Every $\lambda_g$ is an automorphism of~\eqref{eq:G8:2}: the quotient $(gx)^{-1}(gy)$ equals $x^{-1}y$, both boundary actions are right multiplications, and $J$ is fixed. If a triple meets $G$, a simultaneous $\lambda_g$ sends its first element of $G$ to $1_G$. The resulting triples are exactly those of the seven rows, with the constant triple of group elements removed, and substitution in~\eqref{eq:G8:2} gives the two entries; for example $u*(uv)=\lambda_u F(v)$, which is $uF(v)$ if $v\notin \mathcal Y$ and $F(v)\in J$ otherwise. Triples inside $J$ are governed by $K$.
\end{proof}

The sixth row of the table requires that every $c_a$ fail to commute with every $b_{a'}$, and so $G$ must be nonabelian. Two families of groups serve. For $\Gamma=\Z/7\times\Z/3$ with the product
\[
(x,i)(y,j)=(x+2^i y,\,i+j),
\]
the action is well defined because $2^3=1$ in $\Z/7$; associativity follows by composing the multipliers, the identity is $(0,0)$ and the inverse of $(x,i)$ is $(-2^{-i}x,-i)$. We code $(x,i)$ by $7i+x$. For odd $\ell$ the dihedral group $\mathrm{D}_\ell$ of order $2\ell$ is $\Z/\ell\times\Z/2$ with the product
\[
(x,i)(y,j)=(x+(-1)^iy,\,i+j),
\]
identity $(0,0)$ and inverse $(-(-1)^ix,i)$, and we code $(x,i)$ by $x+\ell i$. The elements $(x,0)$ are the rotations and the elements $(x,1)$ the reflections. A reflection conjugates every rotation to its inverse and no nonidentity rotation is an involution, so no reflection commutes with a nonidentity rotation.

\begin{lemma}\label{res:G7:1}
An MNQ of order $22$ exists.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{res:G8:1} with $G=\Gamma$, a tail $J=\{\infty\}$ of one point, $d_\infty=(0,2)$, $b_\infty=(1,0)$ and $c_\infty=(0,1)$. Coding $\infty$ by $21$, the row
\[
f=(0,9,6,7,15,4,19,17,14,5,2,13,11,18,21,8,3,16,12,20,10,1)
\]
lists $F(u)$ for $u=0,\dots,20$ followed by $b_\infty$. Thus $g*(gu)=gF(u)$ for $g,u\in\Gamma$, while for $g=(x,i)$ the point $\infty$ gives $g*\infty=gb_\infty=(x+2^i,i)$ and $\infty*g=gc_\infty=(x,i+1)$. The sixth row of the table holds because $c_\infty b_\infty=(2,1)\ne(1,1)=b_\infty c_\infty$. The program \program{G7/joint_verifier.py} builds the table, checks that it is idempotent and Latin, and compares both bracketings on all $10\,648$ ordered triples; equality holds exactly on the $22$ constant triples.
\end{proof}

\begin{lemma}\label{res:G8:2}
There is an MNQ of order $30$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{res:G8:1} with $G=\Gamma$ and a tail $J$ of nine points, coded $21+a$ for $0\le a<9$. The map $f$, the triples $(d_a,c_a,b_a)$ and the MNQ $K$ of order nine are listed in \program{G8/balanced_orders.py}. This program builds the table~\eqref{eq:G8:2}, checks that it is idempotent and Latin, and compares both bracketings on all $27\,000$ ordered triples; equality holds exactly on the $30$ constant triples.
\end{proof}

\begin{lemma}\label{res:G8:3}
There is an MNQ of order $50$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{res:G8:1} with $G=\mathrm{D}_{17}$ and a tail $J$ of sixteen points, coded $34+a$ for $0\le a<16$. The $b_a$ are the sixteen nonidentity rotations and the $c_a$ are sixteen reflections, so the sixth row of the table holds. On the tail, identified with $\Z/8\times\Z/2$ by coding $(x,i)$ as $8i+x$, we take $K(a,a')=a+\pi(a'-a)$, with the order-$16$ operation used at order $70$ in Lemma~\ref{res:G5:2}. The map $f$ and the triples $(d_a,c_a,b_a)$ are listed in \program{G8/balanced_orders.py}. This program builds the table, checks that it is idempotent and Latin, and compares both bracketings on all $125\,000$ ordered triples; equality holds exactly on the $50$ constant triples.
\end{proof}

\begin{lemma}\label{res:G9:3}
There are MNQs of orders $58$ and $62$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{res:G8:1} with $G=\mathrm{D}_{21}$ and a tail $J$ of $t=16$ or $t=20$ points, coded $42+a$ for $0\le a<t$. The $b_a$ are the first $t$ nonidentity rotations and the $c_a$ the last $t$ reflections in the coding, so the sixth row of the table holds. On the tail, identified with $\Z/(t/2)\times\Z/2$ with the first coordinate as the low digit, we take $K(a,a')=a+\pi(a'-a)$, using for $t=16$ the operation of order $16$ of Lemmas~\ref{res:G5:2} and~\ref{res:G8:3}, and for $t=20$ the operation $H$ on $\Z/10\times\Z/2$ used at order $158$ in Lemma~\ref{res:G6:3}. The maps $f$ and the elements $d_a$, $b_a$, $c_a$ are listed in \program{G9/prolongations.py}. This program builds the two tables, checks that each is idempotent and Latin, and compares both bracketings on all $n^3$ ordered triples; equality holds exactly on the $n$ constant triples.
\end{proof}

\subsection{A prolongation of five blocks}\label{aux:G9}

The last construction joins five copies of an MNQ of odd order and one extra point, with a cross rule that is additive in one factor of the group and twisted by a sign in the other.

\begin{lemma}\label{res:G9:1}
Let $G=G_1\times G_2$ be a product of finite abelian groups of odd order, and let $a_0\in G_1\setminus\{0\}$ and $b_0\in G_2\setminus 3G_2$. Put $\tilde a=(a_0,0)$, $\tilde b=(0,b_0)$ and $\sigma(a,b)=(a,-b)$. Let $H$ be an MNQ on $G$ such that
\[
 H(x,y)\notin\{2x-y,\,2y-x\}\qquad\text{for all distinct } x,y\in G.
\]
Then there is an MNQ of order $5|G|+1$.
\end{lemma}

\begin{proof}
Use labels $i\in\Z/5$, write $x_i$ for the element $x\in G$ with label $i$, and add one point $\infty$. Use $H$ within each label. For distinct labels $i,j$ with $d=j-i$ put
\[
\Phi_d(x,y)=\begin{cases}\sigma(x+y)+\tilde a&\text{if } d=4,\\ x+y&\text{if } d=1,2,3.\end{cases}
\]
The cross rule is $x_i*y_j=\Phi_d(x,y)_{i+3d}$, except that $x_i*(x+\tilde b)_{i+1}=\infty$. Set
\[
x_i*\infty=(2x+\tilde b)_{i+3},\qquad
\infty*y_j=(2y-\tilde b)_{j+2},\qquad \infty*\infty=\infty.
\]
Before the exception is applied, the label table is $(i+j)/2$ in $\Z/5$, which is Latin, and each table between two labels is Latin, by hypothesis or because $\sigma$ is invertible. The exception replaces one cell in each old row and each old column. The displaced outputs $(2x+\tilde b)_{i+3}$ run through all old points once, since doubling is bijective on a group of odd order. They are moved to the last column and the last row, because $2(x+\tilde b)-\tilde b=2x+\tilde b$. This proves that the operation is Latin, and the diagonal is unchanged on the old points.

For the associativity test, classify each product as interior ($I$), ordinary cross ($C$), an exception giving $\infty$ ($F$), a product with $\infty$ on the right ($R$) or on the left ($L$), or $\infty*\infty$ ($K$). A word of four letters lists the two inner products from left to right and then the two outer products. Ignore triples within one label and translate the labels so that the first finite label is $0$. The label patterns whose two bracketings have equal final labels are the following.
\begin{center}
\begin{tabular}{ll}\hline
Input labels & Products \\\hline
$0,0,1$ & $IFCR$ \\
$0,1,1$ & $FILC$ \\
$0,d,0$ for $d=1,2,3,4$ & $CCCC$ \\
$0,4,3$ & $CCFF$ \\
$0,\infty,4$ & $RLFF$ \\
$\infty,0,\infty$ & $LRRL$ \\\hline
\end{tabular}
\end{center}
The program \program{G9/label_check.py} enumerates all label patterns, allowing both $C$ and $F$ for every product at label difference one, and confirms this list. Write $x,y,z$ for the coordinates of the finite inputs.

In $IFCR$ one has $z=y+\tilde b$, and equality of the bracketings gives $H(x,y)+y+\tilde b=2x+\tilde b$. If $x=y$ the left outer product would be of type $F$, not $C$; otherwise the hypothesis on $H$ excludes $H(x,y)=2x-y$. In $FILC$ one has $y=x+\tilde b$, and equality gives $2z-\tilde b=x+H(y,z)$, that is, $H(y,z)=2z-y$. Again $y=z$ would make the right outer product of type $F$, and otherwise the hypothesis applies.

In $CCCC$ consider the coordinate in $G_1$, on which $\sigma$ acts trivially. Write $e_4=a_0$ and $e_1=e_2=e_3=0$. The three input coordinates enter both sides with coefficient one, and the offsets are $e_d+e_{2d}$ on the left and $e_{-d}+e_{3d}$ on the right. Their differences for $d=1,2,3,4$ are $-a_0,a_0,-a_0,a_0$, which are nonzero.

In $CCFF$ both inner products have label difference four. Write $\bar x,\bar y,\bar z$ for the coordinates in $G_2$. The two exceptions require $\bar z=-\bar x-\bar y+b_0$ and $-\bar y-\bar z=\bar x+b_0$, which together give $2b_0=0$, impossible in a group of odd order. In $RLFF$ the two exceptions require $z=2x+2\tilde b$ and $2z-\tilde b=x+\tilde b$. These give $3x=-2\tilde b$, hence $2b_0\in 3G_2$ and $b_0=3b_0-2b_0\in 3G_2$, contrary to the choice of $b_0$. In $LRRL$ the coordinates of the two bracketings for the middle input $y$ are $4y-\tilde b$ and $4y+\tilde b$, which differ because $2b_0\ne0$.

Triples within one label are settled by $H$ or by $\infty*\infty=\infty$. This proves the lemma.
\end{proof}

The twist by $\sigma$ at label difference four is essential: with the additive cross rule $x+y+e_{ij}$ at every difference, a five-label construction of this kind is never an MNQ by Lemma~\ref{res:H1:6}. The two factors of $G$ handle different rows of the label check, $G_1$ the words $CCCC$ and $G_2$ the words $CCFF$ and $RLFF$.

\begin{lemma}\label{res:G9:2}
There is an MNQ of order $46$.
\end{lemma}

\begin{proof}
In Lemma~\ref{res:G9:1} take $G_1=G_2=\Z/3$ and $a_0=b_0=1$, and code $(a,b)$ by $a+3b$ with $0\le a,b<3$. Here $3G_2=0$. Take $H(x,y)=x+P(y-x)$ with
\[
P=(0,3,6,2,7,4,1,8,5).
\]
For $x\ne y$ both forbidden values equal $-x-y$, so the extra condition reads $P(u)\ne-u$ for $u\ne0$. The negatives of $1,\dots,8$ are $2,1,6,8,7,3,5,4$, which differ entrywise from $P(1),\dots,P(8)$. The program \program{G9/prolongations.py} checks that $H$ is an MNQ on all $9^3$ ordered triples and checks the extra condition. It also builds the table of order $46$, checks that it is idempotent and Latin, and compares both bracketings on all $97\,336$ ordered triples; equality holds exactly on the $46$ constant triples.
\end{proof}

\section{Maximally nonassociative quasigroups of order at most 1934}\label{sec:B2}\label{sec:B}

This section treats the orders $2p$ and the balanced orders in $[9,1934]$ and proves Theorem~\ref{h:spectrum}. It gives the explicit data behind the constructions of Section~\ref{sec:10} at these orders and then collects all constructions of the paper in one census.

\subsection{Certificates for the joins and transfers}

The constructions of Sections~\ref{aux:G1}--\ref{aux:G4} apply at the following orders with explicit data. The tails of order $t$ in Lemma~\ref{th:14} are taken from Theorem~\ref{thm:DW} or equal to $1$, and the programs check $1\le t\le q$ and recognize the excluded orders of Theorem~\ref{thm:DW} by trial division.

\begin{lemma}\label{res:G2:5}
There is an MNQ of each of the $73$ orders
\begin{equation}\label{list:G2}
\begin{gathered}
346,466,478,514,562,622,634,694,706,778,802,818,838,862,886,898,934,982,998,\\
1006,1018,1042,1082,1114,1126,1138,1142,1154,1174,1186,1198,1202,1214,1226,1234,1282,\\
1286,1294,1306,1318,1322,1346,1354,1366,1382,1402,1418,1438,1454,1514,1522,1538,\\
1546,1574,1594,1618,1622,1642,1646,1658,1678,1706,1714,1718,1754,1762,1774,1858,\\
1874,1882,1894,1906,1934.
\end{gathered}
\end{equation}
Lemma~\ref{th:14} gives $44$ of them, Lemma~\ref{res:G2:3} gives $14$ and Lemma~\ref{res:G2:4} gives $15$.
\end{lemma}

\begin{proof}
The program \program{G2/certificates.py} contains all data. For Lemma~\ref{th:14} it gives, for each pair $(m,q)$ with $q$ prime, the label tables $P_m,P_{m+1}$ and the abscissae; it enumerates all admissible words, checks~\eqref{eq:G1:3}, and for each full column chooses an MNQ $Q_{a,b}$ on $\F_q$ whose slopes avoid the values excluded by~\eqref{eq:G1:4} in that column, checking this operation on all ordered triples. For Lemma~\ref{res:G2:3} it gives the host $Q$, one triple $A,B,C$ of bijections used on every ordered pair with $c=0$, and the label MNQ $I$, and it checks~\eqref{eq:G2:10} and~\eqref{eq:G2:11}. For Lemma~\ref{res:G2:4} it gives the host and the bijections $A_i$ and checks the disjointness of the sets $E_i$. The program prints the counts $44$, $14$ and $15$ of the three disjoint sets of orders obtained and their union~\eqref{list:G2}.
\end{proof}

\begin{lemma}\label{res:G3:5}
There are MNQs of orders $154=9\cdot17+1$ and $646=43\cdot15+1$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{res:G2:3} with a host $Q$ of order $q+1$ pointed at $0$, a label MNQ $I$ of order $9$ or $43$, and a single triple $A,B,C$ of bijections on all ordered pairs of distinct labels with $c=0$. For $154$ the host is the MNQ of Lemma~\ref{lem:order18}. The program \program{G3/shared_points.py} gives the tables and bijections, checks that both tables are MNQs, that~\eqref{eq:G2:11} holds for all $i\ne j$ and that the three intersections in~\eqref{eq:G2:10} are empty, and finally checks the whole glued table directly.
\end{proof}

The next two lemmas give MNQs at the $32$ orders
\begin{equation}\label{list:G4}
\begin{gathered}
202,214,226,274,298,334,358,362,382,454,502,526,538,566,586,626,\\
698,718,746,766,866,922,926,958,1046,1094,1238,1262,1466,1486,1654,1838.
\end{gathered}
\end{equation}

\begin{lemma}\label{res:G4:2}
There is an MNQ of each order in~\eqref{list:G4} other than $1094$, $1238$, $1262$ and $1838$.
\end{lemma}

\begin{proof}
Lemma~\ref{res:G2:4} gives $25$ of these orders and Lemma~\ref{res:G2:3} gives $362$, $698$ and $766$. For each of the $25$ orders $n$ the program \program{G4/thirty_two_orders.py} gives integers $k,b$ and $m\in\{3,5\}$ with $n=m(kb-1)+1$ and $kb-1>4$, an MNQ on $\Z/b$, an idempotent Latin square $I$ of order $k$ and offsets satisfying~\eqref{eq:G3:3}, and bijections $A_0,\ldots,A_{m-1}$ on the host of Section~\ref{aux:G4} punctured at $(0,0)$. It checks the hypotheses of Lemma~\ref{res:G3:1} on every ordered label triple, and the bijectivity and disjointness required by Lemma~\ref{res:G2:4}; the composite values of $q=kb-1$ are allowed there.

For the other three orders the order, the order of the label MNQ and the order of the host are
\[
 (362,19,20),\qquad(698,41,18),\qquad(766,45,18),
\]
and one triple $A,B,C$ serves on every ordered pair of distinct labels, with $c=0$. The label MNQ of order $19$ is $i\circ j=i+f(j-i)$ modulo $19$ with
\[
 f=(0,2,4,7,18,15,9,12,17,16,8,5,1,6,13,11,3,14,10),
\]
that of order $41$ is $Q_{3,11}$ on $\F_{41}$, and that of order $45$ is given by Lemma~\ref{res:G3:1} with five midpoint labels, fibers of order nine and offsets $c(i,j)=i$. The same program checks each label MNQ on all ordered triples, the inequalities~\eqref{eq:G2:11} for all $i\ne j$, and the bijectivity and~\eqref{eq:G2:10} for each host.
\end{proof}

\begin{lemma}\label{res:G4:3}
There are MNQs of orders $1094$, $1238$, $1262$ and $1838$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{th:14} with $m=17$ and
\[
 (n,q,t)=(1094,61,57),\quad(1238,71,31),\quad(1262,73,21),\quad(1838,103,87).
\]
In each case $q$ is prime, $1\le t\le q$, and $t$ is odd, at least nine and outside $\{11,15,77\}$, so an MNQ of order $t$ exists by Theorem~\ref{thm:DW}. The label tables are an MNQ of order $17$ and a conjugate of the MNQ of Lemma~\ref{lem:order18}. The program \program{G4/thirty_two_orders.py} enumerates the admissible words, checks~\eqref{eq:G1:3}, and supplies each full column $d$ with an MNQ $Q_{a,b}$ on $\F_q$ whose slopes avoid the values excluded by~\eqref{eq:G1:4} in that column, checking it on all ordered triples.
\end{proof}

\subsection{The census}

The orders $2p$ in $[9,1934]$ correspond to the $161$ primes $5\le p\le967$, and there are $33$ balanced orders in the same interval. Table~\ref{tab:census} lists the constructions at all these orders; its rows are disjoint and its counts cumulative.

\begin{lemma}\label{res:G3:6}
\begin{enumerate}[label=\textup{(\roman*)},ref=\thetheorem\textup{(\roman*)}]
\item\label{res:G8:4} Every balanced integer is the order of an MNQ.
\item Every integer $2p\in[9,1934]$ with $p$ prime and $2p\notin\{10,14,26,34,38\}$ is the order of an MNQ.
\end{enumerate}
\end{lemma}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lp{.52\linewidth}c@{}}
\hline
Source & Orders & Count\\
\hline
\multicolumn{3}{@{}l}{Orders $2p\in[9,1934]$}\\
Theorem~\ref{res:G1:4} & the six orders~\eqref{list:G1} & $6$\\
Lemma~\ref{res:G2:5} & the $73$ orders~\eqref{list:G2} & $79$\\
Lemmas~\ref{res:G4:2} and~\ref{res:G4:3} & the $32$ orders~\eqref{list:G4} & $111$\\
Lemma~\ref{res:G6:3} & the $36$ orders~\eqref{list:G6} & $147$\\
Lemmas~\ref{res:G7:1} and~\ref{res:G7:2} & $22,74,86,94,106,122$ & $153$\\
Lemmas~\ref{res:G9:2} and~\ref{res:G9:3} & $46,58,62$ & $156$\\
\hline
\multicolumn{3}{@{}l}{Balanced orders in $[9,1934]$}\\
Corollary~\ref{res:G3:4} & all $2pr$ with $r\ge13$ & $26$\\
Lemma~\ref{lem:order18} & $18$ & $27$\\
Lemma~\ref{res:G3:5} & $154$ & $28$\\
Lemma~\ref{res:G5:2} & $70,98,242$ & $31$\\
Lemmas~\ref{res:G8:2} and~\ref{res:G8:3} & $30,50$ & $33$\\
\hline
\end{tabular}
\caption{Constructions of MNQs at the orders $2p$ and the balanced orders in $[9,1934]$.}\label{tab:census}
\end{table}

\begin{proof}
A balanced integer $2pr$ with $r\le11$ has $(p,r)$ among $(3,3)$, $(3,5)$, $(5,5)$, $(5,7)$, $(7,7)$, $(7,11)$, $(11,11)$, so it is one of $18,30,50,70,98,154,242$. Corollary~\ref{res:G3:4} covers all balanced integers with $r\ge13$, and the remaining seven are covered by the lemmas listed in Table~\ref{tab:census}. This proves~\textup{(i)}.

For~\textup{(ii)}, the six lists of orders $2p$ in Table~\ref{tab:census} are pairwise disjoint, have $156$ elements in all, and leave exactly $10,14,26,34,38$ among the $161$ orders. The program \program{G3/register.py} forms the $161$ orders by trial division and checks that~\eqref{list:G1} and~\eqref{list:G2} are disjoint subsets of them. The program \program{G4/thirty_two_orders.py} checks that~\eqref{list:G4} lies among the $82$ orders that remain, and \program{G6/transversals.py} checks that~\eqref{list:G6} lies among the $50$ orders left after that. The other nine orders are listed explicitly in the table.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{h:spectrum}}]
Let $n\ge9$ be outside the thirteen listed orders. Theorem~\ref{res:G1:4} applies if $n>1934$, and Lemma~\ref{res:G3:6} applies if $n$ is balanced or of the form $2p$ with $n\le1934$. Otherwise $n$ is neither balanced nor of the form $2p$, so Theorem~\ref{thm:DW} applies unless $n$ lies in its finite list. Since $n$ is not one of the thirteen listed orders, this leaves $n\in\{66,88,90,110\}$. These four orders are $22\cdot3$, $22\cdot4$, $18\cdot5$ and $22\cdot5$, and Theorem~\ref{thm:DWproduct} with $m\in\{3,4,5\}$, applied to the MNQs of orders $22$ and $18$ of Lemmas~\ref{res:G7:1} and~\ref{lem:order18}, gives them.
\end{proof}

\section{Restrictions at the undecided orders}\label{sec:H}

This section proves necessary conditions on an MNQ of order $10$, $14$, $26$, $34$ or $38$, the five orders $2p$ left open by Theorem~\ref{h:spectrum}. The bounds on closed subsets and automorphism groups, Proposition~\ref{th:15a} on five-element subsets at order ten, and the statement of Section~\ref{aux:H5} on six elements formed from two points hold for every MNQ of the given order. The other results concern MNQs with a prescribed symmetry or of a prescribed construction.

Throughout, $*$ denotes the operation of the quasigroup under consideration. A subset $D$ is \emph{closed} if $x*y\in D$ for all $x,y\in D$. An \emph{anti-automorphism} is a permutation $s$ with $s(x*y)=s(y)*s(x)$ for all $x,y$. Several arguments concern partial tables, in which only some products are defined. A partial table \emph{violates} the MNQ condition at a nonconstant ordered triple $(x,y,z)$ if $x*y$, $y*z$, $(x*y)*z$ and $x*(y*z)$ are all defined and the last two are equal. Each exhaustive search below enumerates partial tables in a stated normal form and discards those that are not injective in some row or column or that violate the MNQ condition; the programs are in the repository~\cite{code}.

\subsection{Closed subsets and automorphisms}\label{part:H3:2}

A closed subset of an MNQ is small, and the fixed set of an automorphism is closed, so bounds on closed subsets restrict the automorphisms.

\begin{lemma}\label{res:H:closed}
Let $D$ be a nonempty closed subset of an MNQ $Q$ of order $n$. Then $D$ is an MNQ. If $D\ne Q$, then $|D|<n/2$, and either $|D|=1$ or $|D|\ge9$.
\end{lemma}

\begin{proof}
Left and right translations by elements of $D$ are injective and map $D$ into $D$, so they permute the finite set $D$. Thus $D$ is an idempotent quasigroup, and its associative triples are associative triples of $Q$. Let $x\notin D$. For $y\in D$ the column of $y$ already contains every element of $D$ in the rows indexed by $D$, so $x*y\notin D$. The $|D|$ entries $x*y$ with $y\in D$ are distinct, and $x*x=x$ is a further entry of row $x$ outside $D$. Hence $|D|+1\le n-|D|$. Finally there is no MNQ of order $2$ through $8$~\cite[\S1]{DW}. For orders $2$ through $7$ the program \program{G7/automorphisms.c} confirms this by exhausting all idempotent Latin tables of these orders.
\end{proof}

\begin{lemma}\label{res:H:involution}
Let $m$ be odd. No Latin square of order $2m$ admits a fixed-point-free involution $\sigma$ with $\sigma(x*y)=\sigma(x)*\sigma(y)$ for all $x,y$.
\end{lemma}

\begin{proof}
Label the elements of each pair $\{x,\sigma(x)\}$ by the bits $0$ and $1$. The cells form orbits $\{(x,y),(\sigma x,\sigma y)\}$ of size two, and $\sigma$ changes the bit of every entry. The cells in the $m$ rows of bit zero form a set of orbit representatives. Each of these rows is a permutation, so the sum of the output bits over these cells is $m\cdot m$. The cells in the columns of bit zero form another set of representatives, with sum again $m^2$. The two sets of representatives agree on the orbits whose cells have equal row and column bits, and on each of the $m^2$ orbits containing a cell with row bit zero and column bit one they choose the two cells of the orbit, whose output bits differ. Hence the two sums differ by an odd number, a contradiction.
\end{proof}

\begin{lemma}\label{res:G7:3}
If an MNQ of order 10 or 14 exists, its only automorphism is the identity.
\end{lemma}

\begin{proof}
Let $n=10$ or $14$, and suppose that the MNQ has a nonidentity automorphism. A suitable power $\alpha$ of it has prime order $d$. The fixed set of $\alpha$ is closed, so by Lemma~\ref{res:H:closed} it has at most one element.

Suppose first that $\alpha$ has no fixed point. Then $d$ divides $n$, and $d\ne2$ by Lemma~\ref{res:H:involution}. Hence $\alpha$ consists of two cycles of length $p=n/2\in\{5,7\}$. Number them $0,\ldots,p-1$ and $p,\ldots,2p-1$ so that $\alpha$ adds one modulo $p$ in each cycle. The entry $0*p$ differs from $0$ and $p$. If it lies in the second cycle, pass to the operation $x\star y=\tau(\tau(y)*\tau(x))$, where $\tau$ interchanges the two cycles coordinatewise; this is again an MNQ invariant under $\alpha$, because reversing a triple interchanges its two bracketings, and $0\star p=\tau(0*p)$ lies in the first cycle. Then multiply both cycle coordinates by the inverse modulo $p$ of the coordinate of $0*p$. This conjugates $\alpha$ to a generator of the same cyclic group, so the new table is still invariant under $\alpha$, and it has $0*p=1$.

Suppose next that $\alpha$ has a single fixed point $u$. Then $d$ divides $n-1$, so $(n,d)=(10,3)$ or $(14,13)$. In the second case the translations $x\mapsto u*x$ and $x\mapsto x*u$ permute the other $13$ points and commute with their $13$-cycle. A permutation commuting with a $13$-cycle is a power of it, because the image of one point determines the images of all its translates. The two translations therefore commute, so $(u*x)*u=u*(x*u)$ for every $x\ne u$, which is impossible.

There remain the cases $(n,d)=(10,5)$ and $(14,7)$ with $0*p=1$, and $(10,3)$ with the three cycles $\{0,1,2\}$, $\{3,4,5\}$, $\{6,7,8\}$ and the fixed point $9$. The program \program{G7/automorphisms.c} enumerates the idempotent Latin tables invariant under $\alpha$ in these three cases, one orbit of cells at a time, and none survives.
\end{proof}

\begin{lemma}\label{res:H3:2}
At orders $10,14,26,34,38$ respectively at least $45,91,217,363,469$ unordered pairs of distinct points generate the MNQ under multiplication. If at order $2p$ in this list an automorphism of order $p$ exists, every pair of distinct points generates, and the full automorphism group is cyclic of order $p$.
\end{lemma}

\begin{proof}
Let the order be $n=2p$. By Lemma~\ref{res:H:closed} a closed subset other than a point and the whole quasigroup has size between $9$ and $p-1\le18$; call such a subset \emph{nontrivial}. At orders $10$ and $14$ there are none. No nontrivial closed subset contains another, since by Lemma~\ref{res:H:closed} a proper closed subset of an MNQ of order at most $18$ has fewer than nine elements. For the same reason two distinct nontrivial closed subsets meet in at most one point, since their intersection is closed. Let them have sizes $a\le b$ and intersection of size $e$. For $x$ in the first set but not the second, the entries $x*y$ with $y$ in the second set but not the first lie outside both sets: row $x$ already contains every element of the first set in the columns of the first set, and column $y$ contains every element of the second set in the rows of the second set. These $b-e$ entries of row $x$ are distinct, so $b-e\le n-a-b+e$, that is,
\[
 n\ge a+2b-2e\ge a+2b-2.
\]
For $k$ nontrivial closed subsets of sizes $a_1,\ldots,a_k$, counting their union gives $\sum_i a_i-\binom k2\le n$. In particular, no $4$, $5$ or $6$ of them exist at $26$, $34$ or $38$, respectively.

A pair of distinct points fails to generate exactly when it lies in a nontrivial closed subset. The program \program{H3/closed_families.py} maximizes $\sum_i\binom{a_i}2$ over all families of sizes satisfying the two inequalities just proved. The maxima are $108$, $198$ and $234$ at $26$, $34$ and $38$, and subtracting them from $\binom n2$ gives the stated bounds.

Let $g$ be an automorphism of order $p$. Its cycles have length $1$ or $p$, and it cannot have $p$ fixed points, because its fixed set is closed. So $g$ has two $p$-cycles. A nontrivial closed subset is not invariant under $g$, since its size is not a multiple of $p$, and its $p$ distinct images under the powers of $g$ are nontrivial closed subsets, too many for the bounds above. Hence every pair generates. Let $G$ be the automorphism group. An automorphism fixing two distinct points fixes the closed subset they generate, which is everything, so $G$ acts freely on ordered pairs of distinct points and $|G|$ divides $2p(2p-1)$. An involution in $G$ has an even number of fixed points, at most one, and so none, which Lemma~\ref{res:H:involution} excludes. Thus $|G|$ is odd by Cauchy's theorem.

Let $P=\langle g\rangle$. Its normalizer $N$ has odd order and permutes the two orbits of $P$, so it preserves each. In coordinates $(i,x)$ with $i\in\{0,1\}$, $x\in\F_p$ and $g$ adding one to $x$, an element of $N$ conjugating $g$ to $g^c$ has the form $(i,x)\mapsto(i,cx+d_i)$. If $c\ne1$ it has a fixed point in each orbit, hence is the identity, which is absurd. If $c=1$, composing with $g^{-d_0}$ gives an element fixing the first orbit pointwise, so $d_0=d_1$ and the element lies in $P$. Thus $N=P$. Conjugation by $P$ acts on the conjugates of $P$, and a conjugate fixed by $P$ has $P$ in its normalizer, which is the conjugate itself. So $P$ is the only fixed conjugate, and the number $|G|/p$ of conjugates is $1$ modulo $p$. It is odd and divides $2p-1$, and the only such divisor is $1$.
\end{proof}

\begin{lemma}\label{res:H3:3}
At order $26$ the full automorphism group $G$ is one of the following:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $1$, $C_5$ or $C_{13}$;
\item a group of order $2$, $4$ or $8$ fixing pointwise a closed ten-set, nonabelian if its order is $8$;
\item $C_3$ fixing pointwise a closed eleven-set, or $C_2$ fixing pointwise a closed twelve-set.
\end{enumerate}
In \textup{(ii)} and \textup{(iii)} every nonidentity element has exactly that fixed set. If no nonidentity automorphism fixes two points, then $G$ is $1$, $C_3$, $C_{11}$ or $C_{17}$ at order $34$, and $1$ or $C_{19}$ at order $38$.
\end{lemma}

\begin{proof}
We first prove an inequality. Let $F$ be a nonempty closed subset with complement $X$ of size $m$, and let $\Gamma$ be a group of automorphisms fixing $F$ pointwise and acting freely on $X$. For $a\in F$ the maps $\rho_a(x)=x*a$ and $\lambda_a(x)=a*x$ permute $X$ and commute with $\Gamma$. For $a,b\in F$ and $x\in X$ the triple $(a,x,b)$ is nonconstant, so
\[
 \rho_b\lambda_a(x)\ne\lambda_a\rho_b(x).
\]
Identify a $\Gamma$-orbit $O$ with $\Gamma$ through a base point. A permutation of $O$ commuting with $\Gamma$ is then a right multiplication, since it is determined by the image of the base point. If $\Gamma$ is abelian, two such permutations commute, so either no $\lambda_a$ or no $\rho_b$ maps $O$ to itself. In the first case the $|F|$ distinct points $\lambda_a(x)$, for fixed $x\in O$, lie in $X\setminus O$, and similarly in the second case. Hence $|F|\le m-|\Gamma|$ when $\Gamma$ is abelian, and this applies to every abelian subgroup of $\Gamma$. If $\Gamma$ is regular on $X$, the right multipliers representing the maps $\lambda_a$ are distinct from one another and from those representing the maps $\rho_b$, by the displayed inequality and column injectivity, so $2|F|\le m$.

Let $n=2p$ with $p=13,17,19$, and suppose that every nonidentity automorphism fixes at most one point. As in the proof of Lemma~\ref{res:H3:2}, $|G|$ is odd, and if $p$ divides $|G|$ then $G=C_p$ by that lemma. Otherwise every nonidentity $h\in G$ fixes exactly one point. Indeed, a power of $h$ of prime order $q$ has a fixed point because $q$ does not divide $2p$, this point is unique, and $h$ preserves it. Counting the pairs $(h,x)$ with $h(x)=x$ gives $|G|$ times the number of orbits on one side and $|G|-1+2p$ on the other, so $|G|$ divides $2p-1\in\{25,33,37\}$. Every group of order $25$, $33$ or $37$ is abelian, the case $33$ because $3$ does not divide $11-1$. If $|G|=2p-1$, the counting gives two orbits; the fixed point of each nonidentity element is then preserved by the abelian group $G$, so $G$ fixes a point $a$ and acts regularly on the other $2p-1$ points, and the inequality with $F=\{a\}$ gives $1\le0$. Hence $|G|$ is a proper divisor of $2p-1$, which gives the lists at $34$ and $38$ and the case of no fixed points at $26$.

Now let $n=26$ and let some nonidentity automorphism fix $f\ge2$ points. Its fixed set $F$ is closed, so $9\le f\le12$. Let $G_F$ be the pointwise stabilizer of $F$. It acts freely on the complement $X$, since a nonidentity element fixing also a point of $X$ would have a closed fixed set properly containing $F$. Thus $|G_F|$ divides $m=26-f$, and the inequality applied to a subgroup of prime order $q$ gives $f\le m-q$ for every prime $q$ dividing $|G_F|$. This excludes $f=9$, leaves only $|G_F|=3$ at $f=11$ and $|G_F|=2$ at $f=12$, and at $f=10$ leaves $|G_F|\in\{2,4,8\}$ with $|G_F|=8$ only for a nonabelian group: regularity fails because $2f>m$, and an abelian subgroup of order $8$ fails because $10>16-8$.

The set $F$ is the only nontrivial closed subset, since a second one would need $26\ge9+2\cdot10-2$. Hence $G$ preserves $F$, and an element outside $G_F$ fixes at most one point. At $f=10$, Lemma~\ref{res:G7:3} applied to the MNQ $F$ gives $G=G_F$. At $f=11$ or $12$, let $q\ne|G_F|$ be a prime dividing $|G|$. An element of order $q$ lies outside $G_F$. It cannot be fixed-point-free, since $q=2$ is excluded by Lemma~\ref{res:H:involution} and $q=13$ by Lemma~\ref{res:H3:2}, so it fixes one point and $q$ divides $25$, that is, $q=5$. The subgroup $G_F$ is normal, being the kernel of the action on $F$. For the prime $r=|G_F|$, the normal subgroup $G_F$ lies in every Sylow $r$-subgroup of $G$, and in a group of order $r^a$ with $a\ge2$ a normal subgroup of order $r$ is central and so lies in a subgroup of order $r^2$. Hence if $|G_F|=2$ and $4$ divides $|G|$, a subgroup of order $4$ contains $G_F$, and hence contains either an involution outside $G_F$, excluded as before, or an element whose square generates $G_F$; such an element would have all its cycles on the $14$ points of $X$ of length $4$, which is impossible. If $|G_F|=3$ and $9$ divides $|G|$, a subgroup of order $9$ contains $G_F$, and hence contains either a second subgroup of order three, whose elements would fix one point or none although $3$ divides neither $25$ nor $26$, or an element whose cube generates $G_F$, with all its cycles on the $15$ points of $X$ of length $9$. So $G\ne G_F$ requires an element $c$ of order $5$. Since $c$ preserves $F$ and has exactly one fixed point, $f$ is congruent to $0$ or $1$ modulo $5$, so $f=11$ and the fixed point $a$ of $c$ lies in $F$. Then $c$ centralizes the normal subgroup $G_F\cong C_3$, whose automorphism group has order two, and $A=\langle c\rangle G_F$ is abelian of order $15$. Its elements of order three and five have no fixed point in $X$, hence neither have those of order fifteen, so $A$ acts regularly on the $15$ points of $X$; and $A$ fixes $a$. The maps $\lambda_a,\rho_a$ preserve $X$ and commute with $A$, so on $X$ they are right multiplications in the abelian group $A$ and commute, contradicting the displayed inequality.
\end{proof}

\begin{lemma}\label{res:H2:1}\label{part:H2:1}
In any MNQ let $S$ be a set of $k$ elements and $S*S=\{x*y:x,y\in S\}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $k=5$ or $6$, then $|S*S|\ge k+2$.
\item Suppose $S*S\subseteq S\cup\{u\}$ with $u\notin S$. For $k=3,4,7$ the number of cells of $S\times S$ with entry $u$ lies in $\{2,3\}$, $\{4\}$, $\{6,7\}$, respectively. For $k=7$ the entries $u$ cannot be replaced by elements of $S$ so as to give a Latin square on $S$, even allowing repeated replacement symbols.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $S\subseteq S*S$ by idempotence, both parts concern a set with $S*S\subseteq S\cup\{u\}$. Relabel $S=\{0,\ldots,k-1\}$ and $u=k$. The products on $S\times S$ form a $k\times k$ array with entries in $\{0,\ldots,k\}$, idempotent diagonal and injective rows and columns, which does not violate the MNQ condition, where only the products of elements of $S$ are regarded as defined. We normalize by a relabeling of $S$ fixing $0$. The map $x\mapsto0*x$ sends $S\setminus\{0\}$ injectively into $(S\setminus\{0\})\cup\{k\}$ and has no fixed point, because $x$ already occurs in column $x$ on the diagonal. Its graph is therefore a union of disjoint cycles of length at least two and possibly one directed path ending at $k$. Number the vertices of the path first, in order, and then the cycles in nondecreasing order of length, each in cyclic order. The program \program{H2/small_subsets.c} enumerates all arrays with such a first row. It finds none for $k=5,6$; for $k=3,4,7$ the surviving arrays have $2$ or $3$, exactly $4$, and $6$ or $7$ entries $k$, respectively, and for $k=7$ in none of them do the two missing symbols agree in the row and column of every entry $k$, as a Latin replacement requires.
\end{proof}

\subsection{Constructions that do not reach the undecided orders}\label{aux:H1}\label{part:H1:2}

Several of the constructions behind Theorem~\ref{h:spectrum}, suitably restricted, give no MNQ at the undecided orders, and some of them give none at the orders $46=5\cdot9+1$ and $58=3\cdot19+1$, which Lemmas~\ref{res:G9:2} and~\ref{res:G9:3} reach by other means. We treat two-layer operations, joins of three copies at one point, transversal constructions with three or five labels, and one-point prolongations.

\begin{lemma}\label{res:G9:4}
Let $p=13,17,19$. There is no MNQ on $\{0,1\}\times\F_p$ of the form
\[
 (i,x)*(j,x+\delta)=\bigl(\ell_{ij}(\delta),\ x+\alpha_{ij}\delta+\gamma_{ij}\bigr)
\]
with arbitrary functions $\ell_{ij}\colon\F_p\to\{0,1\}$ and arbitrary $\alpha_{ij},\gamma_{ij}\in\F_p$.
\end{lemma}

\begin{proof}
Write $w_{ij}(\delta)=\alpha_{ij}\delta+\gamma_{ij}$. No slope $\alpha_{ij}$ is $0$ or $1$, for otherwise $p>2$ cells of one row or one column would have a single output coordinate, hence at most two distinct entries. Idempotence gives $\gamma_{00}=\gamma_{11}=0$. For $\delta=0$ and $i\ne j$, an output with coordinate $x$ would be one of the two inputs, which cancellation against the diagonal forbids; so $\gamma_{01},\gamma_{10}\ne0$. Scaling all coordinates by $1/\gamma_{01}$ gives $\gamma_{01}=1$ and changes only the arguments of the functions $\ell_{ij}$ and the value of $\gamma_{10}$. There remain $(p-2)^4(p-1)$ normalized coefficient tuples.

By translation it suffices to consider the rows $(i,0)$. In row $(i,0)$ each coordinate $w$ occurs once in each of the blocks $j=0,1$, because $\alpha_{ij}\ne0$, and the two output layers there must differ. So there is a bit $\beta(i,w)$ for which the output layer is $\beta(i,w)+i+j$ modulo two, and the diagonal gives $\beta(0,0)=0$ and $\beta(1,0)=1$. In the columns, the coordinate relative to the column is $w-\delta$, which occurs once per block because $\alpha_{ij}\ne1$. Whenever $w_{0j}(\delta)-\delta=w_{1j}(\delta')-\delta'$ the output layers must differ, that is,
\[
 \beta(0,w_{0j}(\delta))=\beta(1,w_{1j}(\delta')).
\]
Since every row and column is a translate of a row or column through the origin, these equalities are exactly the remaining Latin conditions. They define a graph on the $2p$ bits whose edges for each fixed $j$ form a perfect matching, so it has at most $p$ components. For every normalized tuple the program \program{G9/two_layer.c} tries both bits on each component, except for the two components carrying the bits fixed by the diagonal, and finds that every resulting operation has a nonconstant associative triple.
\end{proof}

We next consider three copies of an idempotent Latin host joined at one point, as in Lemma~\ref{res:G2:2}. Each copy $i\in\{0,1,2\}$ has size $q+1$, and the copies share only the point $\infty$. Give the other points of each copy a bijective coordinate in $\Z/q$, and in copy $i$ define permutations by $L_i(x)=\infty*x$, $R_i(x)=x*\infty$ and $x*T_i(x)=\infty$. For distinct labels $i,j$ let $k$ be the third label. A \emph{signed join} has the cross rule
\[
 (i,x)*(j,y)=(k,\ x+\varepsilon_iy+c_{ij}),\qquad\varepsilon_i\in\{1,-1\},\quad\varepsilon_0\varepsilon_1\varepsilon_2=1,
\]
with six arbitrary constants $c_{ij}$. For a permutation $J$ of $\Z/q$ put $D(J)=\{J(x)-x:x\in\Z/q\}$, and set
\[
 E_i=D(L_i)\cup\varepsilon_iD(R_i),\qquad\Sigma_i=\{x+\varepsilon_iT_i(x):x\in\Z/q\}.
\]

\begin{lemma}\label{res:H1:3}
If a signed join of three idempotent Latin hosts is an MNQ, then the sets $E_i$ are pairwise disjoint, none contains zero, and $|\Sigma_i|+|\Sigma_k|\le q$ whenever $i\ne k$.
\end{lemma}

\begin{proof}
The maps $L_i,R_i$ have no fixed points, by cancellation against the diagonal. Consider triples with two finite inputs of labels $i,j$, in this order, and the point $\infty$ inserted first, last or in the middle. Writing $w=x+\varepsilon_iy+c_{ij}$, the three associativity conditions are respectively
\[
 L_i(x)-x=L_k(w)-w,\qquad\varepsilon_i(R_j(y)-y)=R_k(w)-w,\qquad R_i(x)-x=\varepsilon_i(L_j(y)-y).
\]
In each the two free arguments can be prescribed independently, since the cross rule is Latin. Thus $D(L_i)$ avoids $D(L_k)$, $\varepsilon_jD(R_j)$ avoids $\varepsilon_kD(R_k)$ because $\varepsilon_i\varepsilon_k=\varepsilon_j$, and $\varepsilon_iD(R_i)$ avoids $D(L_j)$. Varying the ordered pair gives the disjointness.

For three distinct labels $i,j,k$, both final products of $((i,x),(j,y),(k,z))$ equal $\infty$ when
\[
 w=x+\varepsilon_iy+c_{ij},\qquad z=T_k(w),\qquad y+\varepsilon_jz+c_{jk}=T_i(x).
\]
For given $x$ and $w$, eliminating $y$ and $z$ shows that this system is solvable exactly when
\[
 w+\varepsilon_kT_k(w)=x+\varepsilon_iT_i(x)+c_{ij}-\varepsilon_ic_{jk}.
\]
Consequently $\Sigma_k$ avoids a translate of $\Sigma_i$, which proves the bound.
\end{proof}

\begin{lemma}\label{res:H1:4}
Let $q$ be an odd prime. If a join of three copies as above with cross rule $(i,x)*(j,y)=(k,a_{ij}x+b_{ij}y+c_{ij})$, where $a_{ij},b_{ij}\ne0$, is an MNQ, then after scaling the coordinates of each copy separately it is a signed join.
\end{lemma}

\begin{proof}
For labels $i,j,i$ with $j\ne i$ the two bracketings have the same output label and involve only cross products. The difference of their coordinates is an affine function on $\F_q^3$ with no zero, hence constant, since a nonconstant affine form over a field has a zero. Comparing the coefficients gives
\[
 a_{ki}a_{ij}=a_{ik},\qquad a_{ki}b_{ij}=b_{ik}a_{ji},\qquad b_{ki}=b_{ik}b_{ji}.
\]
Write $A=a_{01}$ and $B=a_{02}$. The first equation for the ordered pairs $(0,1),(0,2),(1,2),(1,0)$ gives successively $a_{20}=B/A$, $a_{10}=A/B$, $a_{12}=1/B$ and $a_{21}=1/A$. Thus $a_{ij}=r_k/r_i$ with $(r_0,r_1,r_2)=(1,B,A)$, and dividing the coordinate of copy $i$ by $r_i$ makes all first coefficients equal to one. The other two identities in the new coordinates give $b_{ij}=b_{ik}=\varepsilon_i$ and $\varepsilon_k=\varepsilon_i\varepsilon_j$ for every ordering. Substituting $\varepsilon_j=\varepsilon_i\varepsilon_k$ shows $\varepsilon_i^2=1$, and hence the required signs and product.
\end{proof}

For $N=16$ and $20$ let $Q_N$ be the operation $u*v=u+\phi_N(v-u)$ on $\Z/(N/2)\times\Z/2$, where $\phi_{16}$ is the difference permutation of the MNQ of order $16$ used in Lemmas~\ref{res:G5:2} and~\ref{res:G8:3}, and $\phi_{20}$ that of the operation of order $20$ used at order $158$ in Lemma~\ref{res:G6:3}. Both permutations are listed in \program{H1/punctured_joins.c}, which also checks that $Q_{16}$ and $Q_{20}$ are MNQs.

\begin{lemma}\label{res:H1:5}
Take each host to be $Q_{16}$ or $Q_{20}$ or its opposite, with an arbitrary puncture and arbitrary bijective coordinates in each copy. No signed join of three hosts of size $16$ is an MNQ of order $46$, and no join of three hosts of size $20$ with an affine cross rule as in Lemma~\ref{res:H1:4} over $\F_{19}$ is an MNQ of order $58$.
\end{lemma}

\begin{proof}
By Lemma~\ref{res:H1:4} it suffices to treat signed joins. Translations are automorphisms of $Q_N$, so we may puncture at zero. Passing to the opposite host interchanges $L$ and $R$ and inverts $T$, which multiplies $E_i$ and $\Sigma_i$ by $\varepsilon$ (for $\Sigma$ substitute $x=T(u)$) and preserves their sizes. Translating a coordinate does not change $E_i$ and translates $\Sigma$, so we may fix the coordinate of one point. For $q=N-1$, each sign $\varepsilon$ and each size $b$, the program \program{H1/punctured_joins.c} enumerates the sets $M$ of $b$ nonzero residues and all coordinates $A$ with $A(Lu)-A(u)\in M$ and $A(Ru)-A(u)\in\varepsilon M$ for all $u$. For $q=15$ and $b=4$, and for $q=19$ and $b=5$, there is no such coordinate, so every $E_i$ has at least $5$, respectively $6$, elements. For $q=19$ and $b=6$ the smallest $|\Sigma|$ is $11$ when $\varepsilon=1$ and $9$ when $\varepsilon=-1$.

At $q=15$, three disjoint sets of size at least five do not fit among the fourteen nonzero residues, contradicting Lemma~\ref{res:H1:3}. At $q=19$ the three sets $E_i$ are disjoint subsets of eighteen nonzero residues, so each has exactly six elements. At least one sign is positive, so one $|\Sigma_i|$ is at least $11$ and another is at least $9$, contradicting Lemma~\ref{res:H1:3}.
\end{proof}

\begin{lemma}\label{res:H1:6}\label{part:H1:3}
Let $P$ be an idempotent Latin operation on a set $I$ of $m\in\{3,5\}$ labels and $A$ a fixed-point-free permutation of $I$ with $i\mapsto P(i,A(i))$ bijective. Let $G$ be a finite additive abelian group, $e_{ij}\in G$ for $i\ne j$, and $J$ a nonempty set. For $a\in J$ and $i\in I$ let $F_{i,a}$ be a permutation of $G$ such that $x\mapsto x+F_{i,a}(x)$ is a permutation, the sets of cells $\{((i,x),(A(i),F_{i,a}(x)))\}$ for distinct $a$ being disjoint. Take arbitrary idempotent Latin operations on each block $\{i\}\times G$ and on $J$, and the product $(P(i,j),x+y+e_{ij})$ of $(i,x)$ and $(j,y)$ for $i\ne j$; then replace the entry of each cell $((i,x),(A(i),F_{i,a}(x)))$ by $a$, and transfer its former entry to column $a$ in its row and to row $a$ in its column. The resulting operation is not an MNQ. In particular, no operation of Lemma~\ref{res:G6:1} with $m=3$ or $5$ is an MNQ.
\end{lemma}

\begin{proof}
Fix $a\in J$ and write $F_i=F_{i,a}$. For labels $i,j,k$ with $i\ne j$, $j\ne k$ and $k\ne A(j)$ put $p=P(i,j)$ and $v=P(j,k)$. The program \program{H1/label_layouts.py} enumerates all pairs $(P,A)$ for $m=3$ and $m=5$ and confirms the following. For $m=3$ there is always such a triple with $j=A(i)$, $v\notin\{i,A(i)\}$ and $P(A^{-1}(k),k)=P(i,v)$. For $m=5$ there is always such a triple with $j\ne A(i)$, $k=A(p)$ and $v=A(i)$.

For three labels take any $x$, put $y=F_i(x)$ and $h=A^{-1}(k)$, so that $(i,x)*(j,y)=a$. The left bracketing of $((i,x),(j,y),(k,z))$ is the entry transferred to row $a$, namely $(P(h,k),z+F_h^{-1}(z)+e_{hk})$. The right bracketing uses two unmodified cross products and equals $(P(i,v),x+y+z+e_{jk}+e_{is})$. The labels agree, and taking $z=F_h(x+y+e_{jk}+e_{is}-e_{hk})$ makes the coordinates agree, giving a nonconstant associative triple.

For five labels both inner products are unmodified cross products, and both bracketings equal $a$ when
\[
 z=F_p(x+y+e_{ij}),\qquad y+z+e_{jk}=F_i(x).
\]
For fixed $x$ the map $y\mapsto y+F_p(x+y+e_{ij})$ is bijective, being a translate of $u\mapsto u+F_p(u)$, so such $y,z$ exist. The triple is again nonconstant. Lemma~\ref{res:G6:1} is the case $F_{i,a}(x)=Rx+\iota_i(a)$ with $e_{i,A(i)}=0$.
\end{proof}

We turn to one-point prolongations.\label{aux:H2}\label{part:H2:2} Let $\circ$ be an idempotent Latin operation on a finite set $V$, called the \emph{base}. Choose a permutation $f$ of $V$ without fixed points such that $g(r)=r\circ f(r)$ is also a permutation, and call the cells $(r,f(r))$ the \emph{marks}. The one-point prolongation on $V\cup\{\infty\}$ is
\[
 r*c=\begin{cases}\infty,&c=f(r),\\ r\circ c,&c\ne f(r),\end{cases}\qquad r*\infty=g(r),\qquad\infty*c=g(f^{-1}(c)),\qquad\infty*\infty=\infty.
\]
Each removed entry reappears in its row and column on the boundary, so this operation is idempotent Latin. Conversely, let $\infty$ be a point of an MNQ and $f(r)$ the column of $\infty$ in row $r\ne\infty$. Then $f$ is a derangement, and the MNQ is the prolongation of a base along $f$ exactly if
\[
 r*\infty=\infty*f(r)\quad\text{for every }r\ne\infty,
\]
because these are the symbols missing from the row and column of the hole $(r,f(r))$, and filling the holes with them restores an idempotent Latin square. We call this base the \emph{contraction} at $\infty$. A mark is \emph{internal} to a subset $S\subseteq V$ if its row and column lie in $S$.

\begin{lemma}\label{res:H2:2}
If the prolongation is an MNQ, the base has no closed subset of size $3,4,5,6$ or $7$.
\end{lemma}

\begin{proof}
Let $S$ be a closed subset of the base, so that $S*S\subseteq S\cup\{\infty\}$ in the prolongation. Lemma~\ref{res:H2:1} excludes the sizes $5$ and $6$, and the size $7$ because the entries of $\circ$ replace those equal to $\infty$ by a Latin square on $S$. For $|S|=4$, by Lemma~\ref{res:H2:1}\textup{(ii)} all four rows of $S$ have internal marks, one in each column of $S$, so $f(S)=S$ and $S\cup\{\infty\}$ is closed. By Lemma~\ref{res:H:closed} it would be an MNQ of order five. For $|S|=3$ there are at least two internal marks by Lemma~\ref{res:H2:1}\textup{(ii)}, with distinct rows, columns and base entries. Each off-diagonal product of an idempotent Latin square of order three is the third point, so two marks $(x,y),(y,x)$ would have equal entries. Thus two of the marks are $(x,y)$ and $(y,z)$ with $\{x,y,z\}=S$. Then $y*\infty=y\circ z=x$ and $\infty*y=x\circ y=z$, so both bracketings of $(y,\infty,y)$ equal $\infty$.
\end{proof}

\begin{lemma}\label{res:H2:3}
Suppose the prolongation is an MNQ and $S$ is a nonempty closed subset of the base, possibly $V$ itself. For an ordered pair of distinct internal marks $(r,c),(s,d)$ put $a=r\circ c$ and $b=s\circ d$; then $r\ne s$, $c\ne d$ and $a\ne b$. The following are impossible:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $c\ne s$ and either $r\circ(c\circ d)=b$ or $(r\circ s)\circ d=a$;
\item $a=s$ and $b=c$;
\item $a\ne s$, $b\ne c$ and $a\circ d=r\circ b$;
\item for the unique $m$ with $r\circ m=s$, one has $m\notin\{c,s\}$ and $m\circ d=c$.
\end{enumerate}
Moreover, for every nonconstant associative triple $(x,y,z)$ of $(S,\circ)$, one of the four cells $(x,y)$, $(y,z)$, $(x\circ y,z)$, $(x,y\circ z)$ is an internal mark.
\end{lemma}

\begin{proof}
The distinctness conditions hold because $f$ and $g$ are permutations. For (i), the triple $(r,c,d)$ has left bracketing $\infty*d=b$, and, if $c\ne s$, right bracketing $r\circ(c\circ d)$, because the mark in column $d$ is in row $s$ and $c\circ d\ne c$. Similarly $(r,s,d)$ has right bracketing $r*\infty=a$ and left bracketing $(r\circ s)\circ d$, because $r\circ s\ne s$. Cases (ii) and (iii) are the two ways in which the bracketings $a*d$ and $r*b$ of $(r,\infty,d)$ can agree. In (iv) both inner products of $(r,m,d)$ are unmarked and both outer ones are marked; the triple is nonconstant because $r\circ m=s\ne r$. Finally, if none of the four listed cells is marked, both bracketings are those of $\circ$. These arguments use only marks inside $S$, so they apply whatever the other marks are.
\end{proof}

\begin{lemma}\label{res:H2:4}\label{part:H2:3}
Consider a base on a finite additive group of the form
\[
 x\circ y=x+\phi(y-x),\qquad\phi(0)=0,
\]
where $\phi$ and $\delta\mapsto\phi(\delta)-\delta$ are permutations. No one-point prolongation of such a base is an MNQ in the following cases:
\begin{enumerate}[label=\textup{(\roman*)}]
\item every such $\phi$ on $\Z/9$, $(\Z/3)^2$, $\Z/11$ or $\Z/13$;
\item every such $\phi$ on $\F_{25}$ or $\F_{37}$ given by $\phi(\delta)=a\delta$ on squares and $\phi(\delta)=b\delta$ on nonsquares, including $a=b$.
\end{enumerate}
Moreover, a base in this list that is not an MNQ, in particular every base of order $11$ in it, is not isomorphic to a closed subset of the base of any one-point prolongation that is an MNQ.
\end{lemma}

\begin{proof}
Rows and columns of $\circ$ are permutations exactly under the two stated conditions, since a column entry is $y+(\phi(\delta)-\delta)$ with $\delta=y-x$. In the field cases neither slope is $0$ or $1$. For each listed base the program \program{H2/abelian_bases.c} enumerates the admissible $\phi$, with $\F_{25}=\F_5[X]/(X^2-2)$. If the base has a nonconstant associative triple, the program searches for sets of internal marks, with distinct rows, columns and entries, satisfying the pairwise conditions of Lemma~\ref{res:H2:3} and meeting the four cells of every such triple; there is none, which proves the last assertion and the first one for these bases. Only the bases on $\Z/9$, $\Z/13$, $\F_{25}$ and $\F_{37}$ include MNQs. For these the program enumerates all mark permutations $f$ satisfying the pairwise conditions and tests every resulting prolongation, and none is an MNQ. At $\F_{37}$ the mark in row $0$ is restricted to the columns $1$ and $2$. This is legitimate because multiplication by a nonzero square is an automorphism of the base fixing $0$, and $2$ is a nonsquare modulo $37$.
\end{proof}

\begin{corollary}\label{res:H2:5}\label{part:H2:4}
Suppose an MNQ of order $n$ is the one-point prolongation of a base $(V,\circ)$, which need not be an MNQ.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $n=10$ or $14$, no abelian group of automorphisms of the base acts regularly on $V$.
\item If $n=26$ or $38$, the base is not one of the two-slope field operations of Lemma~\ref{res:H2:4}. If $n=26$, the base has no closed five-element subset.
\item If $n=34$, the base contains neither a closed triple nor a closed copy of a base of order $11$ of the form in Lemma~\ref{res:H2:4}. In particular, if $x\circ y=x+\phi(y-x)$ on $\Z/33$, then $\phi$ preserves neither nontrivial proper subgroup, and every unit $u$ for which $x\mapsto ux$ is an automorphism of the base satisfies $u\equiv\pm1\pmod{33}$.
\end{enumerate}
\end{corollary}

\begin{proof}
A regular action identifies $V$ with the acting group through the orbit map at a point, and the group then acts by translations, so the base has the form of Lemma~\ref{res:H2:4}. For $n=10$ the group has order nine: it is cyclic if it has an element of order nine, and otherwise two elements outside one another's cyclic subgroups generate a copy of $(\Z/3)^2$. For $n=14$ the group has prime order thirteen. Lemma~\ref{res:H2:4} excludes all three groups.

For $n=26$ and $38$ the two-slope exclusions are Lemma~\ref{res:H2:4} over $\F_{25}$ and $\F_{37}$. Lemma~\ref{res:H2:2} excludes a closed five-element subset at $n=26$ and a closed triple at $n=34$, and the last assertion of Lemma~\ref{res:H2:4} excludes closed bases of order eleven. If $\phi$ preserved a nontrivial proper subgroup of $\Z/33$, the base would restrict to a translation-invariant operation of order three or eleven on it, which we have just excluded.

If multiplication by $u$ is an automorphism, applying it to $0\circ y=\phi(y)$ gives $\phi(uy)=u\phi(y)$. Hence $\phi$ preserves the subgroups fixed by multiplication by $u$ and by $u^2$. If $u^2\not\equiv1\pmod{33}$, then $u^2\equiv1\pmod3$ and $u^2\not\equiv1\pmod{11}$, so the second subgroup has order three. If $u^2\equiv1$ but $u\not\equiv\pm1\pmod{33}$, the signs of $u$ modulo three and eleven are opposite, and the first subgroup has order three or eleven. Both cases contradict the subgroup exclusion.
\end{proof}

\subsection{Anti-automorphisms}\label{part:H1:1}\label{part:H3:3}

An MNQ of order ten has no anti-automorphism, and an MNQ of order $26$ has none together with an automorphism of order thirteen. In both cases the anti-automorphism determines a normal form, and an exhaustive search excludes it.

\begin{lemma}\label{res:H1:1}
Suppose an MNQ of order $10$ has an anti-automorphism $s$. After relabeling, $s$ fixes $0,\ldots,f-1$, where $f=2$ or $4$, and interchanges $2t$ and $2t+1$ for $f\le 2t\le8$. Writing $h_x=x*s(x)$, the string $h_f\cdots h_9$ can be taken to be one of
\[
 000123,\ 010203\quad(f=4),\qquad 01111111,\ 00011111,\ 01010111\quad(f=2).
\]
\end{lemma}

\begin{proof}
The square of $s$ is an automorphism, so $s^2=1$ by Lemma~\ref{res:G7:3}. The identity is not an anti-automorphism, since commutativity would make $(x,y,x)$ associative for $x\ne y$. Each $h_x$ is fixed by $s$, so the fixed set $F$ is nonempty, and its size $f$ is even. For a moved $x$ and any $y\in F$ the two bracketings of $(x,y,s(x))$ are interchanged by $s$, so $(x*y)*s(x)$ lies outside $F$. These $f$ elements are distinct by cancellation, so $f\le10-f$.

Put $M(x,u)=x*s(u)$. Then $M(u,x)=s(M(x,u))$, so each fixed symbol occurs off the diagonal of $M$ in symmetric pairs, and its multiplicity on the diagonal is even. On the diagonal $M(x,x)=h_x$, and $h_x=x$ for $x\in F$, so each fixed symbol occurs exactly once at a fixed $x$ and an odd number of times among the moved $x$. For $f=4$ these multiplicities are $3,1,1,1$ up to order, and the three equal values either include a full pair $\{x,s(x)\}$ or lie in three different pairs. For $f=2$ they are $1,7$ or $3,5$, and in the latter case there are again the two possibilities for the three equal values. Permuting the moved pairs, interchanging the members of a pair and permuting $F$ all commute with $s$, and they give exactly the displayed representatives.
\end{proof}

\begin{lemma}\label{res:H1:2}
No MNQ of order $10$ has an anti-automorphism.
\end{lemma}

\begin{proof}
For each of the five strings of Lemma~\ref{res:H1:1} the program \program{H1/anti_automorphisms.c} enumerates the tables with the prescribed diagonal and values $h_x$ that are compatible with $s$, filling the pairs of cells $(x,s(u))$, $(u,s(x))$ with entries $v$, $s(v)$ together. No table survives.
\end{proof}

\begin{lemma}\label{res:H3:4}
For $p=13,17,19$, an MNQ of order $2p$ with an automorphism of order $p$ and an anti-automorphism has the following form after relabeling. Write $x_i=(i,x)$ with $x\in\F_p$ and $i\in\{0,1\}$. The operation consists of all common translates of the products
\begin{equation}\label{eq:H3:4}
 0_0*(2u)_0=u_b,\qquad 0_1*(2v)_1=v_b,\qquad 0_0*d_1=u_{1-b},\qquad 0_1*d_0=v_{1-b},
\end{equation}
where $u$ runs over $\F_p$, $v=\pi(u)$, $d=u+v$ and $b=b(u)\in\{0,1\}$. Here $\pi$ and $\id+\pi$ are permutations, $\pi(0)=1$, $a=\pi^{-1}(0)\ne0,1$, $b(0)=0$ and $b(a)=1$. One may take $a\le a^{-1}$ in least nonnegative residues, and $\pi$ is not affine.
\end{lemma}

\begin{proof}
By Lemma~\ref{res:H3:2} the automorphism group is the group of simultaneous shifts. An anti-automorphism $s$ normalizes it, since the two anti-automorphisms in a conjugation cancel, and $s^2$ belongs to it. Hence $J=s^p$ is an anti-automorphism with $J^2=1$, and $J\ne1$ since the identity is not an anti-automorphism. As $x*J(x)$ is fixed by $J$, it does not exchange the two layers. As in the proof of Lemma~\ref{res:H3:2}, $J$ has the form $(i,x)\mapsto(i,cx+d_i)$ with one slope $c$ on both layers, and $J^2=1$ gives $c=\pm1$. Slope $1$ would make $J$ the identity in odd characteristic, so $c=-1$, and moving the origins to the fixed points of $J$ gives $J(x_i)=(-x)_i$.

Applying $J$ and shifting by $2u$ interchanges $0_0$ and $(2u)_0$, so the coordinate of $0_0*(2u)_0$ is $u$; similarly all products within layer one have the midpoint coordinate. The other output with coordinate $u$ in row $0_0$ occurs once in the cross block, say at $d_1$. Applying $J$ and shifting by $d$ gives the last rule, with $v=d-u$. The products within layer one in row $0_1$ use each coordinate once, so the values $v$ are distinct and their layers are as stated. Conversely, these rules with the two permutations fill each row through the origin bijectively and are preserved by $J$ up to translation, so the columns are bijective as well. The diagonal forces the two values of $b$, and in particular $\pi(0)\ne0$. Scaling both layers gives $\pi(0)=1$, and then $a\ne1$ since the sums $d$ at $u=0$ and $u=1$ would coincide. Interchanging the layers inverts $\pi$, and scaling by $1/a$ restores the normalization with $a$ replaced by $1/a$. Finally, if $\pi$ were affine then all four output coordinates would be affine in the difference of the inputs (for the cross blocks invert the affine permutation $u\mapsto d$), which Lemma~\ref{res:G9:4} excludes.
\end{proof}

\begin{lemma}\label{res:H3:5}
No MNQ of order $26$ has both an automorphism of order thirteen and an anti-automorphism.
\end{lemma}

\begin{proof}
At $p=13$ the condition $a\le a^{-1}$ of Lemma~\ref{res:H3:4} leaves $a\in\{2,3,4,5,6,12\}$. For each such $a$ the program \program{H3/packet.c} enumerates the permutations $\pi$ and functions $b$ of Lemma~\ref{res:H3:4} with $\pi$ not affine, inserting all translates of the products~\eqref{eq:H3:4} for one $u$ at a time, and no table survives. The program \program{H3/scan.c} confirms this by an independent enumeration without the normalization of $a$; \program{H3/run_packet.sh} runs both.
\end{proof}

\subsection{Five-element subsets at order ten}\label{aux:H3}\label{part:H3:1}\label{aux:H4}\label{sec:B3}\label{part:H4:3}

This subsection proves Proposition~\ref{th:15a}. For a five-element subset $S$ of a quasigroup of order ten, $e(S)$ denotes the number of cells of $S^2$ whose entry lies outside $S$, as in that proposition, and $U$ denotes the complement of $S$.

\begin{lemma}\label{res:H:balance}
Let $S$ and $U$ be complementary five-element subsets of a Latin square of order ten. Every symbol occurs equally often in $S^2$ and in $U^2$. In particular $e(S)$ is the number of cells of $U^2$ with entry in $U$, and $e(S)+e(U)=25$.
\end{lemma}

\begin{proof}
A symbol occurs five times in the rows indexed by $S$ and five times in the columns indexed by $U$. Subtracting its occurrences in $S\times U$ from both counts gives its occurrences in $S^2$ and in $U^2$.
\end{proof}

\begin{lemma}\label{res:H3:1}
In an MNQ of order $10$ let $S,U$ be complementary five-element sets. Each of $S^2$ and $U^2$ contains an off-diagonal cell whose entry lies in its own set. Equivalently, $6\le e(S)\le19$ for every five-element set $S$.
\end{lemma}

\begin{proof}
By Lemma~\ref{res:H:balance} and the diagonal, $e(S)\ge5$ and $e(S)+e(U)=25$, so it suffices to exclude $e(S)=5$. Then the only entries of $U^2$ in $U$ are on the diagonal, so each symbol of $U$ occurs exactly once in $S^2$. Each column of $S\times U$ and each row of $U\times S$ contains exactly one entry in $S$, because its other half already contains four. Take $S=\{0,\ldots,4\}$ and name the elements of $U$ in order of first appearance in the row-major scan of $S^2$. The program \program{H3/half.c} fills the blocks $S^2$, $S\times U$, $U\times S$ and $U^2$ in this order under these conditions, and no table survives. The program \program{H3/direct.c}, an independent enumeration that also keeps one representative of $S^2$ under relabelings of $S$, finds that already the first three blocks cannot be completed; \program{H3/run_five_sets.sh} runs both.
\end{proof}

\begin{lemma}\label{res:H4:1}
Suppose an idempotent Latin square of order ten has complementary five-element sets $S,U$ with $e(S)=6$. Then $U^2$ has exactly one off-diagonal cell $(r,c)$, the \emph{pivot}, with entry $d\in U$, and $r,c,d$ are pairwise distinct. In $S^2$ each $u\in U$ occurs $1+\mathbf 1_{u=d}$ times. Column $j\in U$ of $S\times U$ contains $1+\mathbf 1_{j=c}$ entries in $S$, and row $i\in U$ of $U\times S$ contains $1+\mathbf 1_{i=r}$ entries in $S$.
\end{lemma}

\begin{proof}
By Lemma~\ref{res:H:balance}, $U^2$ has six entries in $U$, five of them on the diagonal, and each symbol occurs equally often in $S^2$ and $U^2$; this gives the multiplicities in $S^2$. The pivot entry differs from $r$ and $c$ by the Latin property. Column $j$ of $U^2$ contains $4-\mathbf 1_{j=c}$ entries in $S$, out of the five elements of $S$ in the whole column, and the rows are treated in the same way.
\end{proof}

Call a partial table on $S\cup U$ \emph{admissible} if its domain is
\[
 S^2\cup(S\times U)\cup(U\times S)\cup\{(u,u):u\in U\}\cup\{(r,c)\}
\]
for some distinct $r,c\in U$, it is idempotent and injective on every row and column, it does not violate the MNQ condition, and the pivot value $d\in U$ and the counts satisfy the conclusions of Lemma~\ref{res:H4:1}. By that lemma, an MNQ of order ten with $e(S)=6$ restricts to an admissible partial table.

\begin{lemma}\label{res:H4:2}\label{part:H4:1}
In proving that no admissible partial table exists, we may take $S=\{0,1,2,3,4\}$, $U=\{5,6,7,8,9\}$, $d=5$, and the two cells of $S^2$ with entry $5$ to be one of the pairs
\[
 (0,1),(1,0);\qquad(0,1),(1,2);\qquad(0,1),(2,3).
\]
The four other elements of $U$ can be named $6,7,8,9$ in row-major order of first appearance in $S^2$. For each pair it suffices to consider the restrictions to $S^2$ that are lexicographically least, after replacing $6,7,8,9$ by one common marker, among their images under the simultaneous permutations of $S$, followed or not by passage to the opposite operation, that preserve the pair. The pivot $(r,c)$ ranges over all ordered pairs of distinct elements of $\{6,7,8,9\}$.
\end{lemma}

\begin{proof}
An admissible table may be transported by a common permutation of arguments and values. The two cells with entry $5$ are directed edges on $S$ without loops, with distinct tails and distinct heads, by idempotence and injectivity. With two, three or four vertices in their union they form a two-cycle, a directed path or two disjoint edges, and these are the three listed pairs. The opposite operation $x\circ y=y*x$ preserves admissibility, because reversing a triple interchanges its bracketings; it transposes the pivot and interchanges the conditions on the two cross blocks. Among the transported or opposite copies preserving the pair choose one with least pattern. The four elements of $U$ other than $5$ each occur once in $S^2$, so they can then be renamed in order of appearance, and the renaming is applied to the indices in $U$ as well. This may move the pivot, which is therefore not fixed in advance.
\end{proof}

\begin{lemma}\label{res:H4:3}\label{part:H4:2}
There is no admissible partial table.
\end{lemma}

\begin{proof}
The program \program{H4/seq.c} enumerates the admissible tables in the normal form of Lemma~\ref{res:H4:2}: for each of the three pairs, the least patterns of $S^2$, then every filling of $S\times U$, every pivot with value $5$, and every filling of $U\times S$, trying at each step every value that the conditions permit, so that every admissible table in normal form would be completed. The $32\,993$ least patterns admit $58\,579$ pivot insertions after the first cross block, and no partial table in the enumeration gets beyond $20$ of the $25$ cells of $U\times S$. The script \program{H4/run.sh} runs the three cases.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{th:15a}]
Let $S$ be a five-element subset of an MNQ of order ten. Lemma~\ref{res:H3:1} gives $e(S)\ge6$. If $e(S)=6$, the MNQ restricts to an admissible partial table, which Lemma~\ref{res:H4:3} excludes. Hence $e(S)\ge7$, and likewise $e(U)\ge7$, so $e(S)=25-e(U)\le18$ by Lemma~\ref{res:H:balance}.
\end{proof}

\subsection{Six distinct points in even order}\label{aux:H5}

At every even order, each element $x$ of an MNQ admits a partner $y$ for which the six elements formed from $x$ and $y$ by at most two products are distinct.

\begin{lemma}\label{res:H5:1}
In an MNQ fix $x$ and put $L(y)=x*y$ and $R(y)=y*x$. If $Y$ is a subset of odd size with $x\notin Y$ and $L(Y)=R(Y)=Y$, then some $y\in Y$ makes the six elements
\begin{equation}\label{eq:H5:1}
 x,\ y,\ x*y,\ y*x,\ (x*y)*x,\ x*(y*x)
\end{equation}
pairwise distinct. In particular, in an MNQ of even order every $x$ has such a $y$.
\end{lemma}

\begin{proof}
On $Y$ the permutations $RL$ and $LR$ are conjugate by $L$, and their fixed sets are disjoint by the MNQ condition on $(x,y,x)$. The complement $W$ of the two fixed sets in $Y$ therefore has odd size. If $y\in W$ and $Ly=Ry=z$, then $RLz=z$ would imply $Lz=y$ and hence $LRy=y$, and similarly $LRz=z$ would imply $RLy=y$. Thus $z\in W$, and $Lz=x*(y*x)$ differs from $Rz=(x*y)*x$ by the MNQ condition on $(x,y,x)$. Since $W$ is nonempty, some $y\in W$ therefore has $Ly\ne Ry$. The four elements $Ly,Ry,RLy,LRy$ lie in $Y$ and differ from $y$, the first two by cancellation and idempotence and the last two because $y\in W$, and $RLy\ne LRy$ by the MNQ condition. Neither $L$ nor $R$ has a fixed point in $Y$, so $RLy\ne Ly$ and $LRy\ne Ry$, and injectivity gives $RLy\ne Ry$ and $LRy\ne Ly$. This proves the distinctness of~\eqref{eq:H5:1}. For even order take $Y$ to be the complement of $\{x\}$.
\end{proof}

\section{Open problems}\label{sec:open}

The existence of a maximally nonassociative quasigroup remains open at
the thirteen orders of Theorem~\ref{h:spectrum}. Eight of them, $11$,
$12$, $15$, $40$, $42$, $44$, $56$ and $77$, remain from the finite list
of Dr\'apal and Wanless, who ask for the resolution of all the possible
exceptions in their theorem~\cite[\S5]{DW}. They expect constructions at
$40$, $42$, $44$, $56$ and $77$, and regard $11$, $12$ and $15$ as possible
genuine exceptions~\cite[\S1]{DW}. At the other five orders, $10$, $14$,
$26$, $34$ and $38$, the strongest restrictions of Section~\ref{sec:H} that
hold for every maximally nonassociative quasigroup are the bounds on
generating pairs and on the automorphism group (Lemmas~\ref{res:G7:3}, \ref{res:H3:2}
and~\ref{res:H3:3}) and, at order ten, Proposition~\ref{th:15a} and the
absence of anti-automorphisms (Lemma~\ref{res:H1:2}).

For orthomorphisms, Evans~\cite[Problem~27]{Evans} asked which
types of orthomorphisms of $\F_p$, for an odd prime $p$, can be orthogonal to a
nonlinear cyclotomic orthomorphism of index $e$ with $1<e<p-1$; Fear and
Wanless state this question as~\cite[Problem~2]{FW}. A stronger question is
to prescribe the individual cyclotomic orthomorphism and to classify all
its mates.


\begin{thebibliography}{99}

\bibitem{AP} Axiom Math, \emph{Permutations destroying arithmetic progressions in finite abelian groups}, Hexagon preprint, \href{https://hexagonmath.org/2612.07644v1}{hexagon:2612.07644v1}, 2026.

\bibitem{Ax} C. Axler, \emph{New bounds for the prime counting function}, Integers \textup{16} (2016), A22.

\bibitem{BW} A. Bors and Q. Wang, \emph{Cycle types of complete mappings of finite fields}, J. Algebra \textup{591} (2022), 577--610.

\bibitem{code} Axiom Math, \emph{Programs for the finite verifications on progression-destroying permutations}, GitHub repository, \url{https://github.com/AxiomMath/progression-destroying-permutations}, 2026.

\bibitem{DW} A. Dr\'apal and I. M. Wanless, \emph{Maximally nonassociative quasigroups via quadratic orthomorphisms}, Algebr. Comb. \textup{4} (2021), 501--515, doi:10.5802/alco.165.

\bibitem{Evans} A. B. Evans, \emph{Orthomorphism graphs of groups}, Lecture Notes in Mathematics \textup{1535}, Springer, Berlin, 1992.

\bibitem{FW} D. Fear and I. M. Wanless, \emph{Existence results for cyclotomic orthomorphisms}, J. Algebraic Combin. \textup{46} (2017), 1--14, arXiv:2101.00859v1.

\bibitem{LN} R. Lidl and H. Niederreiter, \emph{Finite Fields}, 2nd ed., Encyclopedia of Mathematics and its Applications 20, Cambridge University Press, Cambridge, 1997.


\end{thebibliography}
\end{document}